\documentclass[12pt,a4paper]{article}
\usepackage[margin=30mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,mathrsfs,enumitem,booktabs,array,tabularx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{22,53,88}
\definecolor{sea}{RGB}{0,96,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\newcommand{\F}{\mathbb F_2}
\title{Evasiveness at Every Order for Graph Properties\\ Increasing under Homomorphisms}
\author{David Ganz}
\date{December 2026}
\hypersetup{pdfauthor={David Ganz},pdftitle={Evasiveness at Every Order for Graph Properties Increasing under Homomorphisms},pdfdisplaydoctitle=true}
\begin{document}
\maketitle
\begin{abstract}
Every nonconstant property of simple graphs on $n$ vertices preserved
by homomorphisms between graphs of that order requires all $\binom n2$
adjacency queries in the deterministic worst case. We prove the
stronger assertion that the complex of rejected graphs has nonzero
reduced homology over $\F$. If the first accepted clique with isolates
has fixed size $k\ge3$, every tree has exponentially many
full-depth inputs of each answer. For a fixed property the deficit
of its multilinear degree over $\F$ from $\binom n2$ is eventually
periodic with an explicit period below $k^2$. The proof splits the
orbit complex of a binary tree action into mapping cones and uses
independent blocks to count surviving classes. The method also
applies under homomorphism comparisons confined to an exponentially
small sample of graphs. A matching switch gives further criteria
for general increasing properties. Applications include simultaneous
colouring and clique tests, graph homomorphism problems with varying
templates, and thresholds of Shannon capacity.
\end{abstract}
\medskip
\begin{center}
\begin{minipage}{.88\linewidth}
\color{ink}
\textbf{Scope.} The order $n$ and the property may be chosen together.
The unrestricted Aanderaa--Karp--Rosenberg conjecture remains open.
\end{minipage}
\end{center}
\newpage
\tableofcontents

\section{Introduction}

Consider three tests related to bipartiteness. One can ask whether it contains a triangle, whether it
contains an odd cycle of length at most a given bound, or whether
it is nonbipartite. The first two are sufficient tests for the last.
They can have different answers on the same graph. Nevertheless an
algorithm given only the number of vertices and an oracle for
individual adjacencies faces the same worst case in all three
problems. On some input it has to ask about every unordered pair.

There is a common reason. A graph homomorphism sends a triangle
to a triangle and sends an odd cycle to an odd closed walk, from
which one can extract an odd cycle no longer than the original.
It also pulls a proper two-colouring of the target back to a
two-colouring of the source. Each positive answer is therefore
preserved when a graph is mapped into another graph. The main
result identifies this preservation property as a sufficient
condition for evasiveness at every order, even when the predicate
depends on the order.

\subsection{The problem and the principal results}
All graphs are finite, undirected and simple. A graph on
$[n]=\{1,\ldots,n\}$ is given by $M=\binom n2$ bits. A deterministic
decision tree chooses the next pair as a function of all previous
answers. A property is \emph{evasive} if every correct tree has
a path querying all $M$ pairs. The Aanderaa--Karp--Rosenberg
conjecture asks for this conclusion for every nonconstant
isomorphism-invariant graph property monotone under adding edges,
or equivalently under deleting edges after reversing the output.

Write $G\to H$ if there is a vertex map taking edges to edges.
For a Boolean predicate $P$ the condition in this paper is
\begin{equation}\label{eq:maincondition}
          G\to H\quad\Longrightarrow\quad P(G)\le P(H).
\end{equation}
It implies invariance under isomorphism and monotonicity under
adding edges. It also permits nonadjacent vertices to be identified.
For example, testing whether there is a path on three distinct
vertices is increasing under adding edges, but the path maps onto
a single edge, so the test fails \eqref{eq:maincondition} even
with isolates added to keep the order fixed.

For an increasing predicate let $D_n(P)$ be the family of rejected
edge sets on $[n]$. This is a simplicial complex. We count the
empty face in reduced chains, so the complex consisting of only
that face has a one-dimensional reduced group in degree $-1$.
Write $\beta$ for the sum of the dimensions of the reduced homology
groups with coefficients in $\F$.

\medskip
\noindent\textbf{Main theorem (Theorems~\ref{thm:core} and
\ref{thm:blockcertificate}).}
Suppose $P$ is nonconstant at order $n$ and satisfies
\eqref{eq:maincondition} for graphs of that order. Then
$\beta(D_n(P))>0$. In fact some binary tree action on a block of
at least $n/3$ vertices has a rejection orbit complex with nonzero
homology. Every correct deterministic tree for $P$ has worst-case
depth $M$.
\medskip

No relationship between the original questions on $n$ vertices
and on $n-1$ vertices is required. The proof constructs its own
smaller questions. It first extends the accepted graphs upward
under all homomorphisms. The assumption ensures that this extension
agrees with the given answers on $[n]$. A second operation joins
a test graph to a fixed clique. Both operations preserve
\eqref{eq:maincondition}.

The integer that governs the proof is
\[
 k=\min\{i:P(K_i\sqcup(n-i)K_1)=1\}.
\]
The property accepts every graph containing $K_k$ and rejects
every graph colourable with $k-1$ colours. In the interval
between these extremes the answers need not follow either
test. For $k=3$ the five-cycle lies in that interval. For
larger $k$ one can join a five-cycle to $K_{k-3}$ to obtain
a graph of clique number $k-1$ and chromatic number $k$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\num/\name in {0/2/K_2,4.8/5/C_5,9.6/3/K_3}{
 \begin{scope}[shift={(\x,0)}]
 \ifnum\num=2
 \draw[ink,thick] (-.72,0)--(.72,0);
 \foreach \i in {-.72,.72}{\fill[sea] (\i,0) circle (3pt);}
 \else
 \foreach \i in {1,...,\num}{
  \draw[ink,thick] ({90+360*\i/\num}:1)--({90+360*(\i+1)/\num}:1);
 }
 \foreach \i in {1,...,\num}{\fill[sea] ({90+360*\i/\num}:1) circle (3pt);}
 \fi
 \node at (0,-1.5) {$\name$};
 \end{scope}
}
\draw[-{Stealth},thick] (1.15,0)--(3.38,0);
\draw[-{Stealth},thick] (6.17,0)--(8.3,0);
\node[below] at (0,-1.8) {Rejected};
\node[below] at (4.8,-1.8) {Either answer};
\node[below] at (9.6,-1.8) {Accepted};
\end{tikzpicture}
\caption{At first accepted clique order three the two arrows
are homomorphisms. Neither reverses. Isolates can be added
without changing any answer under \eqref{eq:maincondition}.}
\label{fig:chain}
\end{figure}

The threshold also gives quantitative information. At $k=2$
the only test is whether any edge is present. At the opposite
extreme $k=n$ the only test is completeness. Each admits a tree
with just one rejecting and one accepting full-depth input. For
fixed $k\ge3$ and $n$ increasing, the situation changes.

\medskip
\noindent\textbf{Full-depth inputs (Theorems~\ref{thm:mass},
\ref{thm:renew} and \ref{thm:fib}).}
For every fixed $k\ge3$ there are $2^{\Omega_k(n)}$ inputs of
each answer on which any given deterministic tree must ask every
query. At $k=3$ the bound for each answer is at least $F_{n-2}$,
where $F_1=F_2=1$ are the initial Fibonacci numbers. There are
also lower bounds stratified by the number of edges.
\medskip

The hard inputs may depend on the tree. Counting them is stronger
than exhibiting one full path, but the stated count is small
relative to $2^M$. We do not infer a bounded-error lower bound
from this count.

\medskip
\noindent\textbf{A local hypothesis (Theorems~\ref{thm:modules}
and \ref{thm:mlocal}).}
For an increasing isomorphism-invariant nonconstant property, it
suffices to check \eqref{eq:maincondition} when both graphs admit
a module of size at least $n/3$ built by the prescribed binary
unions and joins of identical copies. This sample has relative
size at most $2^{-5n^2/18+O(n\log n)}$. For certain clique tests,
agreement on graphs with one large independent set of false twins
suffices together with acceptance of the padded clique.
\medskip

A module is a set seen uniformly by each outside vertex. The
sample condition restricts how to verify the hypothesis. The
algorithm is still required to work on all graphs, with no
promise that its input belongs to that sample. A separate promise
result, Theorem~\ref{thm:host}, shows that if within-part edges
are known to be absent for a given partition, every remaining
query is still needed in the worst case whenever the restricted
homomorphism test is nonconstant.

\medskip
\noindent\textbf{Degree and parity (Theorems~\ref{thm:parity}
and \ref{thm:period}).}
For a single homomorphism-increasing predicate across orders
with first accepted clique $k\ge3$, take the least power of two
$h$ with $2^h\ge k$ and put $d=2^h-1$. The deficit
\[
       \binom n2-\deg_{\F} P_n
\]
is eventually periodic with period $d<k^2$, is eventually
at most $d-1$, and is determined in that range by the truth
tables through order $3d-2$. Here $P_n$ is the multilinear
polynomial representing the predicate on Boolean inputs.
At $k=3$ the deficit is one at $n\equiv2\pmod3$ and zero
otherwise, for every $n\ge3$.
\medskip

For $n=5$ this gives a concrete contrast. An increasing test
preserved by homomorphisms that first accepts the triangle has
degree nine over $\F$ but deterministic query complexity ten.
The top coefficient misses an obstruction retained by homology.

\subsection{How a layer map forces the last query}
We give a short account of the proof before entering the chain
calculations. Start by swapping just two vertices. A fixed graph
has a common outside neighbourhood for the pair. There are two
possibilities for the edge between them. Without the edge they
fold to one vertex. With the edge they form a clique of size two.
The two families of rejected outside choices are nested complexes,
and the fixed complex records the inclusion between them.

For a larger block of $2^h$ vertices take all symmetries of a
complete rooted binary tree on the block. An invariant graph
chooses some of the $h$ internal levels. Choosing $j$ levels
gives a graph with a clique of size $2^j$ and a colouring by
$2^j$ colours. Thus, for the purpose of our test, all choices of
$j$ levels have the same effect. The outside choices form a chain
of complexes
\[
          X_h\lhook\joinrel\longrightarrow X_{h-1}
                \longrightarrow\cdots\longrightarrow X_0 .
\]
The chain complex of the orbit selections splits into shifted
mapping cones of these inclusions. Consequently acyclicity of
the rejection complex would force all the displayed homology maps
to be isomorphisms. An alternating sum of face counts would record
only one number and allow cancellations between these comparisons.

Three situations illustrate the contradiction.
\begin{enumerate}
\item When the block is large enough to contain an accepted
clique, the final layer is void. The bottom layer can still
carry the homology of a smaller nonconstant test.
\item When the block clique is one vertex short of acceptance,
any attachment is forbidden. Adding back the contracted vertex
as an isolate induces the zero map on homology. The reason is
that one may give it a fixed leaf edge without leaving the
rejected family.
\item When the bottom layer and final layer carry too little
information, one can select an intermediate clique size $a$.
Filtering by the set of attachments identifies an intermediate
homology group with that of the smaller question asking whether
the join with $K_a$ is accepted.
\end{enumerate}
The choice of block and the arithmetic of the ranges are given in
Section~\ref{sec:inductivecore}. The key quantifier is that
one block suffices for each pair $(n,k)$. This allows us to
transfer the result to properties that agree on its invariant
graphs alone. To count many classes we use several blocks instead,
exhibiting cycles whose designated faces are maximal even after
all cross-block orbit variables have been included.

\section{Relation to earlier results}\label{sec:prior}

\subsection{Worst-case query complexity}
Rosenberg \cite{RRosenberg} posed the graph recognition problem.
Best, van Emde Boas and Lenstra \cite{RBest} formulated the sharper
equality question. The classical general lower bounds of Rivest
and Vuillemin \cite{RRV} and Kleitman and Kwiatkowski \cite{RKK}
establish quadratic growth. Kahn, Saks and Sturtevant
\cite{TKSS} connected decision trees to collapsibility and used
group actions to prove evasiveness for prime-power orders.
Oliver's theorem \cite{ROliver} is central in that approach.
General lower bounds were further improved by Korneffel and
Triesch \cite{RKT} and Scheidweiler and Triesch \cite{RST},
the latter obtaining a leading constant of $1/3$ in units of
$n^2$. Miller \cite{TMiller} surveys the fixed-point machinery.
For investigations of orders twice a prime see Angel and Borja
\cite{RAB}.

Condition \eqref{eq:maincondition} restricts the predicate at a
given order while leaving the order arbitrary. At a prime power the deterministic depth assertion follows
already from \cite{TKSS}. At other orders the first accepted clique
can be anywhere from two to $n$. The single-block action used
here generally fixes many vertices of the underlying graph. We
keep the maps between its fixed layers, then use induction on an
outside graph for a possibly different property. The argument
needs only the 2-group case of Smith theory, for which we include
a chain proof. The inference from large Betti numbers to many
full-depth inputs uses the decision-tree method of Jonsson
\cite{TJonsson}.

\subsection{Subgraphs and homomorphic images}
Bollob\'as \cite{RBollobas} proved the all-orders deterministic
result for clique containment. Chakrabarti, Khot and Shi
\cite[Theorems 5.1, 5.3 and 5.5]{RCKS} established results for
fixed subgraph containment on arithmetic progressions, eventual
evasiveness for bipartite patterns and results for combinations
of tests. Their work also treats minor-closed properties.
Babai, Banerjee, Kulkarni and Naik \cite{RBBKN} proved a bounded
deficit for fixed subgraph containment and a conditional eventual
result via primes in arithmetic progressions. The preprint of
Ruilin Shi \cite[Theorems 1.1 and 1.2]{RShi} proves eventual
evasiveness for a fixed subgraph and for avoiding a fixed finite
family. Its argument compares congruences for several primes.

The two orders of quantification are worth distinguishing. A
fixed source $F$ gives a family of quotient graphs, and containment
of one of those quotients is precisely $F\to G$. The fixed-family
result applies eventually to that example. Here the source may
depend on $n$, and the conclusion starts as soon as the predicate
is nonconstant. Conversely, an injective copy of an arbitrary
fixed graph need not survive a homomorphism. For example, a
four-cycle folds to an edge. Our result does not give an
all-orders theorem for arbitrary fixed subgraph containment.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lXX@{}}
\toprule
Result & Hypothesis & Orders covered\\
\midrule
\cite{RBollobas} & Containment of a clique & Every nonconstant order\\
\cite{TKSS} & Any nonconstant monotone graph property & Prime powers\\
\cite{RShi} & Fixed finite family of nonempty edge patterns & All sufficiently large orders\\
Theorem~\ref{thm:core} & Upward closure under homomorphisms at the given order & Every nonconstant order\\
Theorem~\ref{thm:mlocal} & Ordinary monotonicity and closure on the specified sample & Every nonconstant order\\
\bottomrule
\end{tabularx}
\end{center}

For a test defined at a fixed order, the question of whether a
chosen list of accepted patterns forces all queries can always
be phrased using finitely many subgraphs. This observation alone
does not prove the desired statement by an eventual theorem.
The eventual threshold may depend on the very list chosen to
represent the property. The extension and clique reductions in
this paper avoid moving the order past a threshold of that kind.

\subsection{Alternating counts, algebraic degree and other models}
The use of topology and fixed graphs to study alternating
subgraph counts also features in work on counting induced
subgraphs \cite{RRS,RDRSW,RRSW,RFR}. Curticapean and Neuen
\cite{RCN} relate alternating enumerators to the degree of graph
polynomials. In Section~\ref{sec:degree} the alternating sum
appears as an ordinary Boolean coefficient. In characteristic
two we can eliminate a whole block of universal vertices even
with an arbitrary fixed pattern of absent pairs elsewhere. This
produces an explicit period for the top coefficient layers.
The mechanism differs from logical modular counting in its
hypotheses and in the restriction to parity.

In the randomized setting Sun and Wang \cite{RSW} give a general
bounded-error lower bound of order $n^{3/2}$ in the cited version.
Our deterministic result counts inputs forcing a full path for
a fixed tree. A randomized procedure can move these inputs with
its seed. We record the direct consequence for always correct
algorithms, keeping probabilities separate from worst-case depth.
Likewise the degree estimates imply bounds in the exact quantum
model by Beals and coauthors \cite{RBeals}. No equality between
these models is used.

\subsection{Organization}
Sections~\ref{sec:tchains} and \ref{sec:tsmith} establish the
homological tools, including the tail estimate used to count
hard inputs by size. Sections~\ref{sec:core}--\ref{sec:inductivecore}
prove the principal theorem. Sections~\ref{sec:mass} and
\ref{sec:renew} treat multiplicity. Sections~\ref{sec:mswitch}--%
\ref{sec:mlarge} weaken the comparison hypothesis. Sections
\ref{sec:hosts}--\ref{sec:period} concern promises and coefficients.
The final applications use templates and asymptotic graph parameters.

\section{From queries to augmented chains}\label{sec:tchains}

The passage from a decision tree to homology is classical. Kahn, Saks
and Sturtevant \cite{TKSS} use the collapsibility forced by a
nonevasive tree. Jonsson \cite{TJonsson} gives the finer bound by
Betti numbers on the number of evasive faces of each dimension.
We give the chain argument for the bound we need. It allows a property
to become constant during a restriction, and it retains the contribution
of the edgeless graph even in a complex having no vertices.

\subsection{Ground sets and grading}

A complex $D$ on a finite set $E$ is a collection of subsets closed
under taking subsets. A member of $E$ may be absent from all
faces. For instance, after prescribing some edges of a graph, an
individual further edge may force acceptance immediately. Keeping
such edges in the ground set makes it possible to compare the decision
tree and the chain complex throughout a restriction.

For an increasing Boolean function on $2^E$, take $D$ to be its
zero set. In the graph application $E=\binom{[n]}{2}$, and the
zeros are the rejected labelled graphs. There are two different
complexes with no one-element faces:
\[
 \varnothing,\qquad \{\varnothing\}.
\]
The first, called void, occurs when every input is accepted.
The second occurs when the only rejected input is the empty set.
It can also arise from the full simplex on an empty ground set.
In particular, the ground set matters in describing the decision
problem even if it plays no role in its homology.

Use $\F=\mathbb F_2$ and let $C_d(D)$ have as basis the faces
of cardinality $d$. The boundary is
\[
 \partial S=\sum_{e\in S} S\setminus\{e\}.
\]
The empty sum is the zero vector. Every deletion of two elements
occurs twice in $\partial^2$, so this is a chain complex. All
groups in negative degrees are zero. In degree zero a nonvoid
complex has a copy of $\F$ spanned by the empty face. A one-element
face has boundary equal to this basis element. Thus
\[
 H_d(D)=H_d(C(D))=\widetilde H_{d-1}(D;\F),
 \qquad C(D)=\bigoplus_{d\ge0}C_d(D),
\]
with the augmented conventions just specified. In particular
$H_0(\{\varnothing\})=\F$ whereas $C(\varnothing)=0$.
We write
\[
 \beta_d(D)=\dim_{\F}H_d(D),\qquad
 \beta_{\ge t}(D)=\sum_{d\ge t}\beta_d(D),\qquad
 \beta(D)=\beta_{\ge0}(D).
\]
For negative $t$, take $\beta_{\ge t}=\beta$.
For a pair $A\subseteq D$ we use the same symbols with $(D,A)$
as argument for the quotient chains $C(D)/C(A)$. We say
\emph{acyclic} when every homology group in this grading vanishes.
The void complex is acyclic in this sense.

If $e\in E$ can be adjoined to every face of $D$, the operation
\[
 h_e(S)=
 \begin{cases}
 S\cup\{e\},&e\notin S,\\
 0,&e\in S
 \end{cases}
\]
satisfies $\partial h_e+h_e\partial=1$. Indeed for a face missing
$e$, the summands obtained by deleting an original element cancel
in pairs, leaving only deletion of $e$. For a face containing
$e$, only deletion and reinsertion of $e$ survives. This calculation
includes the empty face. It proves acyclicity of any cone, in
particular of a full simplex on at least one element.

\subsection{A chain calculation for one query}

For a chain map $f:B\to A$ of degree zero put
\[
 \operatorname{Cone}(f)_d=A_d\oplus B_{d-1},
 \qquad
 \partial(a,b)=(\partial a+f(b),\partial b).
\]
Here $A$ and $B$ denote chain complexes. The shift by one records
the use of an extra element. We use the same notation when $f$
is an inclusion of complexes and the intended map on chains is clear.
For a graded group $V$ we use $V[s]_d=V_{d-s}$.

\begin{lemma}[Cone calculation]\label{lem:cone}
There is a natural short exact sequence
\[
 0\longrightarrow \operatorname{coker} H_d(f)
 \longrightarrow H_d(\operatorname{Cone}(f))
 \longrightarrow \ker H_{d-1}(f)
 \longrightarrow 0 .
\]
In particular the cone is acyclic exactly when all the homology
maps are isomorphisms. For finite complexes its total Betti number
is
\[
 \beta(A)+\beta(B)-2\sum_d\operatorname{rank} H_d(f).
\]
\end{lemma}

\begin{proof}
A cycle $(a,b)$ gives a cycle $b$ with $f(b)=\partial a$.
Projection therefore gives the indicated map to the kernel.
Every class in that kernel has a representative $b$ with such
a choice of $a$. If $b=\partial c$, adding the boundary of
$(0,c)$ gives a representative $(a+f(c),0)$. The image of a
cycle $a'$ under $a'\mapsto(a',0)$ is a boundary precisely if
$a'=\partial u+f(v)$ for a cycle $v$. These are the asserted
kernel and cokernel. All maps commute with maps of the input
diagram. Summing dimensions proves the formula.
\end{proof}

We record also the exactness rule for a short exact sequence of
chain complexes $0\to A\to B\to C\to0$. The relevant sequence is
\[
 \cdots\longrightarrow H_{d+1}(C)
 \xrightarrow{\delta} H_d(A)\longrightarrow H_d(B)
 \longrightarrow H_d(C)\xrightarrow{\delta}H_{d-1}(A)
 \longrightarrow\cdots .
\]
To define $\delta$, lift a cycle to $B$ and take its boundary,
which lies in $A$. Changing the lift adds a boundary in $A$,
and lifting a change of representative by a boundary has no effect
on the class. A class in $C$ lifts to a cycle just when this
boundary can be removed by changing the lift in $A$. A cycle in
$B$ projecting to a boundary can be changed by a boundary to lie
in $A$. Finally a cycle in $A$ bounding in $B$ is obtained by
lifting the projection of its bounding chain. These three checks
give exactness. In particular a finite filtration with acyclic
successive quotients and zero initial term has acyclic total
complex. A filtration with acyclic terms below its final quotient
gives a homology isomorphism onto that quotient.

For $e\in E$ define complexes on $E\setminus\{e\}$ by
\[
 D_0=\{S\subseteq E\setminus\{e\}:S\in D\},\qquad
 D_1=\{S\subseteq E\setminus\{e\}:S\cup\{e\}\in D\}.
\]
These are the deletion and link. In a decision tree they are the
rejection complexes after observing absence and presence. The
inclusion $D_1\subseteq D_0$ follows from monotonicity. The faces
containing $e$ contribute the shifted chains of $D_1$, and deletion
of $e$ acts by the inclusion into $D_0$. Hence
\[
 C(D)=\operatorname{Cone}\big(C(D_1)\longrightarrow C(D_0)\big).
\]
In particular
\begin{equation}\label{eq:tdel}
 \beta_d(D)\le\beta_d(D_0)+\beta_{d-1}(D_1).
\end{equation}
The same description is valid when $D_1$ is void. A missing
query element can therefore be retained until the actual query
is made.

\subsection{How many inputs force all the queries?}

For a deterministic decision tree $\mathcal T$, let $L_d(\mathcal T)$
count the rejected inputs of cardinality $d$ on whose paths every
element of $E$ is queried. An input is counted only once even if a
query is repeated. A deterministic tree may be pruned by removing
repeat queries and terminating whenever the remaining function
is constant. Neither operation increases $L_d$.

\begin{proposition}[Decision-tree obstruction {\cite{TKSS,TJonsson}}]
\label{prop:dt}
For every correct deterministic decision tree on a finite ground set,
\[
 L_d(\mathcal T)\ge\beta_d(D)
\]
in every cardinality $d$. In particular if $\beta(D)>0$ and the
property is nonconstant then the worst-case deterministic query
complexity is $|E|$. When $|E|\ge1$, at least $\beta_d(D)$
accepted inputs of cardinality $d+1$ also force all the queries.
\end{proposition}

\begin{proof}
Use the pruned tree. On an empty ground set the single input is
either rejected, contributing a single face in degree zero, or
accepted, giving the void complex. In both cases the estimate holds.
On a nonempty ground set a constant function has a full simplex
or the void complex, both acyclic. Otherwise query $e$ at the root.
The two subtrees satisfy the assertion by induction. A rejected
input using all queries is obtained either on the absent branch
at size $d$ or on the present branch at residual size $d-1$.
Summing and applying \eqref{eq:tdel} proves the estimate.
Reading all bits gives the matching upper bound on the depth.

At every final query at full depth there are two inputs consistent
with the previous answers. They must have opposite values or the
tree would have terminated earlier. Monotonicity forces the
absent answer to be rejection and the present one to be acceptance.
These pairs are disjoint, proving the final assertion. All the
input paths counted in the pruned tree also use every element
in the original tree.
\end{proof}

The argument gives a distributional lower bound for exact algorithms.
If elements are included independently with probability $p\in(0,1)$
and $N=|E|\ge1$, the probability of querying all $N$ elements is
at least
\begin{equation}\label{eq:tprob}
 \sum_{d=0}^{N-1}\beta_d(D)p^d(1-p)^{N-d-1}.
\end{equation}
Each matched pair has the indicated combined probability, and a
complex on $N$ elements has $\beta_N=0$ since a face of size $N$
would make it the full simplex. Conditioning on the random seed
gives the same statement for an always correct randomized algorithm
terminating almost surely. Indeed, because the input set is finite,
almost every seed gives a terminating correct algorithm on every
input simultaneously. In particular some fixed input has probability
at least the displayed sum of forcing all queries over the random
seed. For $p=1/2$ the bound is $2^{1-N}\beta(D)$. This argument
makes no assertion about bounded-error algorithms.

\begin{example}[A check on the indexing]
Suppose the function accepts precisely the sets of size at least
$k$, where $1\le k\le N$. Its rejection complex has only one
possible nonzero homology group, in cardinality $k-1$, of dimension
$\binom{N-1}{k-1}$. To see this, fix $e\in E$. Use the following basis.
For each $(k-1)$-set $S$ missing $e$, take the boundary of
$S\cup\{e\}$ in the ambient simplex. It is supported on rejected
faces, and its only term missing $e$ is $S$. These cycles are
independent, and there are no boundaries from degree $k$. Every
cycle in degree $k-1$ is a combination of them by applying
$\partial h_e+h_e\partial=1$ in the ambient simplex.
In lower degrees $h_e$ stays in the rejection complex, proving
acyclicity there. The proof works for $k=1$ as well.

A tree reading elements in a fixed order stops once $k$ present
or $N-k+1$ absent answers have been seen. It uses the last query
exactly when the first $N-1$ elements contain $k-1$ present ones.
Its probability of reaching that query is exactly
\eqref{eq:tprob}. This illustrates that the count by cardinality
can be sharp even for highly symmetric functions.
\end{example}

\section{Fixed sets and the Smith inequality}\label{sec:tsmith}

The group actions used here permute edge positions, sometimes
interchanging the ends of a simplex of the rejection complex.
A fixed point in the interior of that simplex need not be a
vertex. We explain the passage to a complex with one element per
orbit, including the degree convention. The argument is a
finite simplicial form of Smith theory \cite{TSmith}. For a
treatment in the setting of evasiveness see Miller \cite{TMiller}.
We include the Betti number estimate since the later decompositions
can give more than a single nonzero class.

\subsection{The complex on edge orbits}

Let a finite group $G$ act on $E$ by permutations preserving $D$.
Write $E/G$ for the set of orbits, including orbits which cannot
occur in a face. Define
\[
 D^G=\left\{\mathcal S\subseteq E/G:
              \bigcup_{O\in\mathcal S}O\in D\right\}.
\]
Some authors use fixed-complex notation for the subcomplex on
individually fixed vertices. Throughout this paper the notation
$D^G$ refers to the displayed orbit construction. It also defines
a pair $(D^G,A^G)$ for each invariant subcomplex $A$.

The geometry behind this convention can be seen directly. Write
the realization of a complex as the set of nonnegative coordinate
vectors of sum one with support a face. For a $G$-fixed vector $x$,
the coordinates are constant on each orbit. The correspondence
\[
 y_O=\sum_{e\in O}x_e,\qquad x_e=y_O/|O|\quad(e\in O)
\]
is a homeomorphism between the fixed space in the realization
and the realization of $D^G$. These coordinates are real, even
when the homology field has characteristic two. If neither complex
has vertices the formula is interpreted as a map of empty spaces.
One still distinguishes the void complex and $\{\varnothing\}$
on chains.

In $C(D^G)$ the degree of a basis vector is the number of selected
orbits, regardless of their lengths. Sending the vector to the
union of its orbits in $C(D)$ does not usually give a degree-preserving
map, much less a chain map. For a single orbit of size two the
boundary in the orbit complex removes the whole pair, while
the original boundary removes one member at a time. This is
why a comparison of the two chain complexes needs care.

\begin{theorem}[Smith inequality]\label{thm:smith}
Let $G$ be a finite $2$-group of permutations of the ground set
of a pair of finite complexes $A\subseteq D$, preserving both.
For every integer $t\ge0$,
\[
 \beta_{\ge t}(D^G,A^G)\le\beta_{\ge t}(D,A).
\]
In particular, taking $A$ void gives
$\beta_{\ge t}(D^G)\le\beta_{\ge t}(D)$ and
$\beta(D^G)\le\beta(D)$. Acyclicity passes to the orbit complex.
If $A\hookrightarrow D$ induces homology isomorphisms in all
degrees then so does $A^G\hookrightarrow D^G$.
\end{theorem}

We give the proof in three steps. First we pass to a subdivision
on which every setwise invariant simplex is pointwise fixed.
Next we establish the inequality for an involution on such a
complex by a single exact sequence. Finally we return to orbit
complexes and iterate the involution case.

\subsection{Subdivision with the empty face retained}

For nonvoid $D$, define $\operatorname{sd}D$ to have as vertices
the nonempty faces of $D$ and as simplices the strict chains of
such faces ordered by inclusion. Include the empty chain.
Put $\operatorname{sd}\varnothing=\varnothing$, so in particular
$\operatorname{sd}\{\varnothing\}=\{\varnothing\}$. A permutation
preserving a chain as a set fixes each of its members, since their
cardinalities are distinct. Thus any face of the subdivision
stabilized as a set is stabilized pointwise.

For use with relative chains we verify that subdivision preserves
homology naturally for inclusions. The following elementary
argument is the acyclic carrier proof of subdivision invariance,
as in \cite[Sections 13 and 17]{TMunkres}. An augmented chain map
on nonvoid complexes will send the empty face to the empty face.
For each nonempty face $S$ of a source complex, suppose one specifies
an acyclic nonvoid target subcomplex $B(S)$, with
$B(S')\subseteq B(S)$ whenever $\varnothing\ne S'\subseteq S$.
Say a chain map is supported in these choices if the image
of each $S$ lies in $C(B(S))$. If two such augmented chain maps
$f,g$ are given, they are chain homotopic by a homotopy with the
same support condition.

Indeed put $h(\varnothing)=0$ and proceed in increasing order of
the cardinality of $S$. Suppose $\partial h+h\partial=f+g$
has been obtained on all proper subfaces. The vector
\[
 f(S)+g(S)+h(\partial S)
\]
is supported in $B(S)$ and has boundary zero by the equation on
proper subfaces. Since $B(S)$ is acyclic, it is the boundary of
some vector $h(S)$ in $C(B(S))$. This proves the homotopy
equation. The resulting homotopy restricts to a subcomplex whenever
the prescribed supports for faces in that subcomplex lie inside
the desired smaller target. These choices therefore descend to
quotient chains for pairs. Maps differing by such a homotopy
induce identical homology maps, since their sum on cycles is a
boundary.

Define $s:C(D)\to C(\operatorname{sd}D)$ by sending the empty
face to the empty flag (the degree-zero basis vector) and each nonempty face $S$ to the sum of
the maximal flags of its nonempty subfaces ending at $S$.
For example, for $S=\{a,b\}$ the two flags are
\[
 \{a\}\subset\{a,b\},\qquad \{b\}\subset\{a,b\}.
\]
Deleting the last member gives the original endpoints, while the
two copies of the central vertex cancel. In general, deleting
a member other than the last from a maximal flag leaves a gap
of size two, counting from the empty set if the first member
was deleted. There are exactly two ways to fill the gap. These
contributions cancel, and deleting the last member gives the
flags of the codimension-one faces, each once. Thus $s$ is
a chain map. It is natural for simplicial inclusions and
permutations.

For an inverse on homology choose a total ordering of $E$. Send
a nonempty face $S$, as a vertex of the subdivision, to its least
element. On a flag send the simplex to the set of images when they
are distinct and to zero otherwise. Send the empty flag to the
empty face. This gives a chain map $r$. Indeed all images lie in
the largest face of the flag. If a repeated image occurs, a
deletion can give a nonzero term only when there was exactly one
repeated pair and no other repetition. The two possible deletions
then cancel. If all images are distinct, the boundary formula
commutes with the map term by term.

For $rs$ and the identity take $B(S)$ to be the simplex on
$S$. For $sr$ and the identity take the subdivision of the
simplex on the largest face of the source flag. This latter
complex is a cone with apex that largest face. Both choices
respect inclusions, and both prescribed complexes are acyclic
by the cone contraction. Thus $s$ and $r$ are inverse up to
chain homotopy. The same supports work on any subcomplex $A$
and hence on the pair. For a void source there are no choices
to make. This proves
\begin{equation}\label{eq:tsd}
 H_d(\operatorname{sd}D,\operatorname{sd}A)
       \simeq H_d(D,A)
\end{equation}
in every degree. The order chosen to construct $r$ need not be
invariant under any permutation. It is the forward map $s$
which respects the group action.

\subsection{A boundary calculation for involutions}

Let $\tau$ act on a pair $(K,L)$ and satisfy $\tau^2=1$.
For now assume every setwise invariant simplex of $K$ is fixed
pointwise. Let $(K_0,L_0)$ be the subcomplexes of pointwise
fixed faces, with the empty face retained whenever present.
Write
\[
 C=C(K,L),\qquad B=C(K_0,L_0),\qquad
 N=1+\tau,\qquad U=\operatorname{im} N .
\]
All these chain spaces have the grading above. The operator $N$
commutes with the boundary and $N^2=0$ over $\F$. Moreover
\begin{equation}\label{eq:tker}
 \ker N=B\oplus U
\end{equation}
as chain complexes. To verify the formula, use the basis of faces
of $K$ outside $L$. On a two-element orbit the kernel and the
image are each spanned by the sum of the two faces. On a singleton
orbit the kernel is the whole line and the image is zero. These
singleton basis vectors are exactly the basis of $B$. The
pointwise hypothesis ensures that the boundary of a singleton
orbit vector lies in $B$. This last condition is what could
fail before subdivision.

The short exact sequence
\[
 0\longrightarrow B\oplus U\longrightarrow C
       \xrightarrow{N} U\longrightarrow0
\]
gives an exact segment
\[
 H_{d+1}(U)\longrightarrow H_d(B)\oplus H_d(U)
             \longrightarrow H_d(C).
\]
Consequently
\[
 \dim H_d(B)+\dim H_d(U)
       \le\dim H_{d+1}(U)+\dim H_d(C).
\]
Summing for $d\ge t$ telescopes to
\begin{equation}\label{eq:ttelescope}
 \sum_{d\ge t}\dim H_d(B)+\dim H_t(U)
      \le \sum_{d\ge t}\dim H_d(C).
\end{equation}
Finiteness ensures that the upper end contributes zero.
In particular this controls the entire upper tail of the
Betti numbers. It need not compare Betti numbers one degree
at a time.

\begin{proof}[Proof of Theorem~\ref{thm:smith}]
For an involution on $(D,A)$ apply \eqref{eq:ttelescope} to
$(K,L)=(\operatorname{sd}D,\operatorname{sd}A)$.
The fixed vertices of this subdivision are precisely nonempty
faces that are unions of orbits. Their inclusion order is
the order of the nonempty faces of $D^{\langle\tau\rangle}$.
It follows that the pointwise fixed subcomplex is canonically
the subdivision of that orbit complex, also on the subcomplex
from $A$. Apply \eqref{eq:tsd} to both pairs and drop the
nonnegative term $\dim H_t(U)$. This proves the assertion for
a group of order two, including the case of a trivial action.

For a larger nontrivial $2$-group take a central subgroup $Z$ of
order two. Such a subgroup exists because noncentral conjugacy
classes have even cardinality, so the center has even size, and
a nonidentity element of the center has a power of order two.
The quotient $G/Z$ acts on the set of $Z$-orbits. Every orbit
of this quotient action corresponds to a single $G$-orbit by
taking its union. The face condition in the iterated orbit
complex is therefore precisely the original face condition for
the union of the selected $G$-orbits:
\[
 (D^Z)^{G/Z}\cong D^G,\qquad (A^Z)^{G/Z}\cong A^G .
\]
Apply induction on the order of the group and then the involution
case for $Z$. The identity group gives the base case. The relative
isomorphism assertion follows from the exact sequence of the
inclusion and its quotient chains, since vanishing of relative
homology in all degrees is equivalent to the inclusion inducing
isomorphisms.
\end{proof}

\subsection{What survives passage to edge orbits}

Consider a single orbit $E$ of length $2^h$, with a cyclic group
acting transitively. Let $D$ consist of the proper subsets of $E$.
The orbit complex has only the empty face and has $\beta_0=1$.
The original complex has $\beta_{2^h-1}=1$ and no other homology,
as the threshold example shows. In this case the total inequality
is sharp, but the degree of the unique class changes by $2^h-1$.
Thus a class in an orbit complex cannot simply be lifted to a
class of the same degree on the original edges.

For a graph property the inequality nonetheless has a direct
query interpretation. If $D$ is the rejection complex on a
nonempty set of edges and a $2$-group of permutations preserves it,
then any correct deterministic decision tree has at least
\[
 \beta_{\ge t}(D^G)
\]
rejected inputs with at least $t$ edges on which all queries are
made. The same number of accepted inputs with at least $t+1$
edges force all queries. This follows by summing
Proposition~\ref{prop:dt} and using Theorem~\ref{thm:smith}.
The inputs so obtained need not be invariant. The group acts on
the function alone, and at no point do we require equivariance
of the algorithm.

One can also transfer the weighted estimate \eqref{eq:tprob}
when $1/2\le p<1$. Put $w_d=p^d(1-p)^{N-d-1}$ for
$0\le d<N$. Then
\[
 \sum_{d=0}^{N-1}w_d\beta_d(D)
   =w_0\beta(D)+\sum_{t=1}^{N-1}(w_t-w_{t-1})\beta_{\ge t}(D).
\]
The coefficients on the right are nonnegative. Replacing $D$ by
$D^G$ there gives a lower bound, and the same summation identity
translates it back to the weighted sum on the orbit complex.
The exponents in $w_d$ still use the original number $N$ of
edges. This estimate comes from ordering the possible sizes
of hard inputs, without assigning independent probabilities to
edge orbits.

Finally, acyclicity of an orbit complex is only a consequence
of hypothetical acyclicity of the original complex. In the
arguments below the useful direction is to exhibit nonvanishing
after the action. Two facts make this possible. The chain
calculation uses the number of chosen orbits as degree, so that
deleting an entire internal edge orbit has degree minus one.
And the remaining edge choices may depend on which internal
orbits were chosen, so their inclusions, including maps between
nonvoid and void layers in the allowed direction, enter the
boundary itself.

\section{A threshold in the homomorphism order}\label{sec:core}

A homomorphism $G\to H$ is a map of vertices taking every edge to
an edge. All graphs here are finite, undirected, simple and loopless.
Nonadjacent vertices may coalesce. Two graphs are homomorphically
equivalent if there are homomorphisms in both directions. We use
the elementary language of the homomorphism order as in \cite{CHN}.
Call a property $P$ \emph{homomorphism-increasing} if
\[
                 P(G)=1,\quad G\to H\quad\Longrightarrow\quad P(H)=1 .
\]
In particular its value is constant on each equivalence class.
It is increasing under the addition of edges, and it is invariant
under isomorphisms.

For a property defined at all orders, let $D_s=D_s(P)$ be the
complex whose faces are the edge sets of rejected graphs on $[s]$.
Its ground set is $\binom{[s]}2$. We use the cardinality grading
and coefficients $\F$ throughout. Thus $H_d(D_s)$ stands for
reduced homology in ordinary degree $d-1$, including the convention
for the empty face.

\begin{theorem}\label{thm:core}
Let $P$ be a property on graphs of order $n$, increasing under
homomorphisms between graphs of that order. If $P$ is nonconstant
then
\[
                    H_d(D_n(P))\ne0\quad\text{for some }d\ge0 .
\]
In particular every deterministic adjacency decision tree computing
$P$ has worst-case depth at least $\binom n2$, and querying all
pairs attains this depth.
\end{theorem}

A useful feature of the proof is that a single subgroup of
permutations already detects nonvanishing. Its support will contain
at least a third of the vertices. We will specify this stronger
conclusion in Theorem~\ref{thm:blockcertificate}. The order of
the block will depend on $n$ and on one integer extracted from $P$.
No bound on the size of a description of $P$ is involved.

\subsection{Working at several orders}
The following extension allows induction with auxiliary properties.
Given $P$ only at order $n$, set
\[
 P^\uparrow(H)=1\quad\Longleftrightarrow\quad
 \text{there exists an accepted graph $G$ of order $n$ with $G\to H$}.
\]
Composition gives homomorphism monotonicity at all orders. The
identity map and the assumed implication at order $n$ give equality
with $P$ there. This definition even specifies the value on the
graph with zero vertices. Hence we may work with a global property
and omit the arrow. The argument does not require that the properties
originally given at any two orders be consistent.

Assume that $P$ is nonconstant at order $n$. Necessarily $n\ge2$.
The edgeless graph is rejected and the complete graph accepted.
Since all nonempty edgeless graphs are equivalent to $K_1$, the
integer
\[
               k=\min\{i\ge1:P(K_i)=1\}
\]
exists and $2\le k\le n$. We call it the first accepted clique
order. Any graph mapping to $K_{k-1}$ is rejected. Any graph
containing $K_k$ is accepted. The two tests can leave gaps, since
clique number and chromatic number can differ. The proof will use
induction to handle the gaps, without imposing any particular
decision on them.

The complexes below the threshold and at the threshold have
especially simple descriptions.
\begin{enumerate}
\item For $1\le s<k$, $D_s$ is the full simplex on
$\binom{s}{2}$ possible edges. For $s=1$ this is the complex
$\{\varnothing\}$, whose sole nonzero group is $H_0=\F$.
For $2\le s<k$ the simplex is acyclic.
\item Put $M=\binom{k}{2}$. The complex $D_k$ is the boundary of
the simplex on $M$ edges. Indeed any graph with a missing edge
maps to $K_{k-1}$ by identifying the two endpoints of that edge
and keeping the other vertices distinct. The complete graph is
accepted. Thus $H_{M-1}(D_k)=\F$ and every other group is zero.
\item At every order $s\ge k$ the property is nonconstant. The
edgeless graph remains rejected and a graph containing $K_k$
exists. In particular, the induction hypothesis at a smaller
order $s$ will apply as soon as $k\le s<n$.
\end{enumerate}

Here is a fact about the natural inclusion when one more vertex is
allowed. It explains why a single fixed complex suffices even
when a block is one vertex short of the first accepted clique.

\begin{lemma}[Adding an isolated vertex]\label{lem:leaf}
For $k\ge3$ and $s\ge1$, the inclusion
$\iota_s:D_s\hookrightarrow D_{s+1}$ that leaves the new vertex
isolated induces the zero map in every degree.
\end{lemma}
\begin{proof}
An isolated vertex can be sent to any old vertex, so the map is
well defined. Write $z$ for the new vertex, fix an old vertex $w$
and put $e=zw$. For every rejected graph $G$ on the old vertices
we claim that $G+e$, with $z$ now a leaf, is rejected.

If $w$ has a neighbour $u$ in $G$, send $z$ to $u$ and fix the
old vertices. This maps $G+e$ to $G$. If $w$ has no neighbour
but $G$ has some edge $xy$, send $w,z$ to $x,y$ and fix all
other old vertices. This too is a homomorphism to $G$, since $w$
has no old incidences. If $G$ has no edges, the graph $G+e$ maps
to $K_2$ and $2<k$. All cases give rejection.

Consequently $D_{s+1}$ contains the entire simplicial cone over
the copy of $D_s$ with cone point $e$. The inclusion factors
through this acyclic cone. Equivalently, on a basis face $\sigma$
put $h(\sigma)=\sigma\cup\{e\}$. The equation
$\partial h+h\partial=\iota_s$ holds over $\F$, including on
the empty face.
\end{proof}

The map to the old graph in this proof may depend on the face.
The chain homotopy uses the same edge $e$ for every face. This
distinction is essential. A face-dependent choice of extra edge
would not by itself define a cone.

\section{The fixed complex of a binary block}\label{sec:binaryblock}

\subsection{Internal and external choices}
Let $b=2^h$ with $h\ge1$, and $n=b+r$ with $r\ge0$.
Identify $b$ of the vertices with the leaves of a complete rooted
binary tree of depth $h$. The group $\Gamma_b$ consists of all
root-preserving tree automorphisms acting on those leaves and
fixing the other $r$ vertices individually. Its order is $2^{b-1}$.
Indeed each of the two child subtrees carries its own automorphism
and there is an independent choice to interchange the children,
giving order $2|\Gamma_{b/2}|^2$ starting with $|\Gamma_1|=1$.
The action on leaves is transitive.

Internal unordered pairs have $h$ orbits. Number them $1$ through
$h$ by the height of the least common ancestor above the leaves.
The first orbit is the sibling matching. The last consists of all
pairs going across the two children of the root. Height is
invariant, and any two ancestors of the same height can be
carried to each other. Within the two children of such an ancestor
the two leaves can then be placed independently. This proves the
orbit assertion. For each outside vertex there is a single orbit
of edges from it to the block. Every pair of outside vertices
is a separate orbit.

A fixed graph can therefore be encoded by three data
\[
 S\subseteq[h],\qquad
 G\subseteq\binom{[r]}2,\qquad J\subseteq[r].
\]
We identify a graph with its edge set when the vertex set is
specified. The set $S$ selects internal orbits, $G$ records the
outside graph, and $J$ lists the outside vertices adjacent to the
whole block. Let $\mathcal B_b(P;r)$ denote the orbit complex of
$D_{b+r}$ under $\Gamma_b$. Its faces are precisely the triples
giving rejected graphs. Each orbit selected contributes one to
the cardinality grading in $\mathcal B_b(P;r)$, regardless of
the number of original edges in it.

\begin{lemma}\label{lem:internalclique}
The internal graph for $S$ is homomorphically equivalent to
$K_{2^{|S|}}$. The equivalence persists in the presence of $G,J$
when the replacement clique has the same outside incidences.
\end{lemma}
\begin{proof}
At height zero the graph is a single vertex. At level $i$ from
the bottom, combine two copies of the graph already built. When
$i\notin S$ take their disjoint union. A clique of the old size
still exists and the same colours can be used on both copies.
When $i\in S$ use the complete join, adding all edges across
the copies. Two old cliques combine into a clique of twice the
size and two disjoint palettes give a colouring with twice the
number of colours. This constructs a clique and a proper colouring
of equal size at every level. The final size is $2^{|S|}$, and
the clique and colouring give the two homomorphisms. Extend each
by the identity on the outside. The endpoints of a block-to-outside
edge remain adjacent because all block vertices have the same
outside neighbourhood.
\end{proof}

For a positive integer $a$ write $B_a(G,J)$ for the graph
obtained from $G$ by adjoining a clique of order $a$ adjacent
to all vertices in $J$ and to none in $[r]\setminus J$. Define
\[
      X_j(r)=\{(G,J):P(B_{2^j}(G,J))=0\},\qquad 0\le j\le h .
\]
Use the same outside edge and attachment ground set for all these
complexes. In particular an attachment is a single variable even
when it stands for many edges. By Lemma~\ref{lem:internalclique},
\[
 (S,G,J)\in\mathcal B_b(P;r)\quad\Longleftrightarrow\quad
                       (G,J)\in X_{|S|}(r).
\]
Increasing the clique size preserves acceptance by inclusion, so
\begin{equation}\label{eq:layers}
 D_{r+1}=X_0(r)\supseteq X_1(r)\supseteq\cdots\supseteq X_h(r).
\end{equation}
Here the extra vertex in $D_{r+1}$ records the attachments. When
$2^j\ge k$ the layer is void, since even its empty outside choice
is accepted. If $2^j<k$, its empty outside choice is rejected by
mapping the isolated outsiders into the clique.

\begin{example}
For $b=4$, the first internal orbit is a matching of size two,
and the second is a complete bipartite graph with two vertices
in each part. Both graphs map to an edge and both contain an
edge. They can have different numbers of edges without changing
the layer. Selecting both orbits gives $K_4$. For $k=4$ this
leaves two copies of $X_1(r)$ over the base $X_0(r)$ and a void
layer over the pair of orbits. The two copies share their
boundary in the base. Passing to their sum over $\F$ cancels
that component of the boundary. The next lemma applies this
cancellation simultaneously to all levels.
\end{example}

\subsection{Splitting the orbit chains}
We write $C[j]$ for the degree shift $C[j]_d=C_{d-j}$. Working
over $\F$ removes the signs in the shifted differentials.
For an inclusion of complexes the same letter can stand for the
map of chains it induces. For a fixed $r$ abbreviate $X_j=X_j(r)$
and let $f_j:X_{j+1}\hookrightarrow X_j$.

\begin{lemma}[Layer decomposition]\label{lem:layers}
There is a chain isomorphism
\[
 C(\mathcal B_b(P;r))\ \cong\
 \bigoplus_{j=0}^{h-1}
 \left(\operatorname{Cone}(C(f_j))[j]\right)^{\oplus\binom{h-1}j}.
\]
Consequently the orbit complex is acyclic exactly when all maps
$f_j$ induce homology isomorphisms. Acyclicity of $D_{b+r}$ implies
these isomorphisms.
\end{lemma}
\begin{proof}
Write $V=\F^h$ with basis $e_1,\ldots,e_h$ and identify a set
of internal orbits $S$ with the square-free exterior monomial
$e_S=\bigwedge_{i\in S}e_i$. Since the outside choices depend on
$S$ only through $|S|$, as graded spaces the chains are
\[
 \bigoplus_{j=0}^h\bigwedge^j V\otimes C(X_j),
 \qquad\deg(e_S\otimes c)=|S|+\deg c .
\]
The empty exterior product contributes the full $C(X_0)$.
Similarly the tensor with the empty outside face is present
exactly when that layer is nonvoid. On a basis vector the
differential takes the form
\[
 e_S\otimes c\longmapsto
 e_S\otimes\partial c+
 \sum_{i\in S}e_{S\setminus\{i\}}\otimes f_{|S|-1}(c),
\]
where the last sum is absent when $S$ is empty. In each wedge
degree the second part contracts the wedge with the linear
functional $\lambda(e_i)=1$ and includes the chain into the
preceding layer.

Set $v=e_1$ and $w_i=e_i+e_1$ for $2\le i\le h$. These form a
basis with $\lambda(v)=1$ and all $\lambda(w_i)=0$. For a fixed
$T\subseteq\{2,\ldots,h\}$ of size $j$, write $w_T$ for the
product of the corresponding $w_i$. The subspace
\[
 w_T\otimes C(X_j)\ \oplus\
 (v\wedge w_T)\otimes C(X_{j+1})
\]
is a subcomplex. Indeed contraction kills $w_T$ and takes
$v\wedge w_T$ to $w_T$. The differential on the two coefficients
is $(x,y)\mapsto(\partial x+f_j(y),\partial y)$. This is the
indicated shifted cone. All the displayed spaces for different
$T$ form a direct sum by the basis change, with the claimed
multiplicities. Apply Lemma~\ref{lem:cone} to each summand.
For the final implication apply Theorem~\ref{thm:smith} to
$\Gamma_b$.
\end{proof}

\begin{corollary}\label{cor:coreendpoints}
Write $\beta(X)=\sum_d\dim H_d(X)$ and let $\rho(f)$ denote the
sum of the ranks of the homology maps of $f$. Then
\begin{align*}
 \beta(D_{b+r})&\ge\beta(\mathcal B_b(P;r))\\
 &=\sum_{j=0}^{h-1}\binom{h-1}j
  \bigl(\beta(X_j)+\beta(X_{j+1})-2\rho(f_j)\bigr)\\
 &\ge\beta(X_0)+\beta(X_h)-2\rho(X_h\hookrightarrow X_0).
\end{align*}
In particular a zero map on homology between the extreme layers
gives the sum of their total Betti numbers as a lower bound.
\end{corollary}
\begin{proof}
The first inequality is Smith's bound. Each cone contributes the
total dimension of the kernel and cokernel of the corresponding
homology map, by its exact sequence. Shifts preserve the total.
For composable linear maps $A\to B\to C$, the dimension of
the kernel of the composite is at most the sum of the two kernel
dimensions. Indeed the image of that kernel under the first map
lies inside the second kernel. The dual statement applies to
cokernels. Take all degrees together and iterate along the chain
of maps, using that every displayed binomial coefficient is
at least one.
\end{proof}

The endpoint estimate can lose all the information. If $X_0$
and $X_h$ are both acyclic but one intermediate $X_j$ is not,
some cone must still have homology. We next give a criterion for
this situation by computing the whole homology of a layer inside
a short range of outside orders.

\section{Attachment sets and a smaller graph property}
\label{sec:attachments}

For graphs on disjoint sets write $F*H$ for the complete join.
Fix $a=2^j<k$ and put
\[
                    P_a(F)=P(F*K_a),\qquad t=k-a .
\]
A homomorphism on $F$ extends by the identity on $K_a$, so $P_a$
is again homomorphism-increasing. Its first accepted clique order
is $t$ since $K_i*K_a=K_{i+a}$. In the following reduction $G[J]$
is the induced graph on the vertices with all their attachments
selected.

\begin{lemma}\label{lem:attachmenttest}
If $r<k$, then
\[
       (G,J)\in X_j(r)\quad\Longleftrightarrow\quad
                          P_a(G[J])=0 .
\]
\end{lemma}
\begin{proof}
The join $G[J]*K_a$ occurs in $B_a(G,J)$ as an induced subgraph.
Thus rejection of the latter implies rejection of the former.
For the other direction set $d=\max\{a,r-|J|\}$. There is a
homomorphism
\[
 B_a(G,J)\longrightarrow G[J]*K_d
\]
fixing $J$. Send the block clique injectively into $K_d$ and send
the $r-|J|$ other outside vertices injectively into the same
clique. The two injections may reuse vertices because no edges
run from those outside vertices to the block. All required edges
to $J$ are present. If $d=a$, the target is rejected by hypothesis.
If $d>a$, then $|J|+d=r<k$, so the target is again rejected.
This proves the converse.
\end{proof}

The inequality on $r$ is needed for this argument. With $r=k$
an outside $K_k$ and $J=\varnothing$ give acceptance for every
$a<k$, whereas $P_a$ on the graph with no vertices is false.
The induction will use the preceding lemma only with a controlled
number of outside vertices.

\begin{proposition}[Attachment shift]\label{prop:attachment}
Suppose $a=2^j<k$ and $2\le k-a\le r<k$. There is an isomorphism
in each degree
\[
                H_d(X_j(r))\ \cong\ H_{d-r}(D_r(P_a)).
\]
\end{proposition}

\begin{proof}
Filter $C(X_j(r))$ by the number of attachment variables present.
Thus $F_l$ is the span of faces $(G,J)$ with $|J|\le l$ and
$F_{-1}=0$. These are subcomplexes because deleting an edge of
$G$ preserves $J$ and deleting an attachment decreases its size.
For any fixed $J$ denote by $Z_J$ the complex of outside edge
sets $G$ with $P_a(G[J])=0$. Lemma~\ref{lem:attachmenttest}
gives
\[
                    F_l/F_{l-1}\cong
                  \bigoplus_{|J|=l} C(Z_J)[l].
\]
Indeed all terms of the differential deleting an attachment
vanish in the quotient. An empty outside edge set contributes
in shifted degree $l$ whenever it is allowed.

For a proper subset $J$, choose $x\notin J$ and choose any
other outside vertex $y$. Such a choice exists because $r\ge2$.
The edge $xy$ does not affect $G[J]$. Adjoining this edge to
every permitted face of $Z_J$ stays in $Z_J$. In the present
range $t\ge2$ ensures that the edgeless graph on $J$ is rejected
by $P_a$, including when $J$ is empty. Thus $Z_J$ is a cone.
Each quotient below the top level is acyclic. Starting with
$F_{-1}$ and using the exact sequence of successive quotients,
$F_{r-1}$ is acyclic as well.

At level $r$ the sole set is $J=[r]$, with $Z_{[r]}=D_r(P_a)$.
The quotient map from $F_r$ therefore induces the asserted
isomorphism. At chain level it discards all faces missing an
attachment, and on a face with every attachment it forgets the
$r$ attachment variables. This explains the degree shift.
\end{proof}

\begin{example}
For $k=6$, $a=4$ and $2\le r\le5$, the first accepted clique
order for $P_a$ is two. Consequently $D_r(P_a)$ has just the
empty face and $X_j(r)$ has exactly one nonzero group, of rank one
in degree $r$. An outside edge prevents rejection precisely when
both its endpoints have selected attachments, since a single edge
in $G[J]$ suffices. This calculation works even if the original
property has different values on different $K_6$-free graphs
of chromatic number at least six.
\end{example}

\subsection{Two endpoint obstructions}

The next two observations handle different ways in which the
attachment calculation can reach the boundary of its range.

\begin{lemma}\label{lem:missboundary}
If $r=k-1$ and $2\le a=2^j<k$, the inclusion
$X_j(r)\hookrightarrow X_0(r)$ is not surjective on homology.
\end{lemma}
\begin{proof}
The target is $D_k$, the boundary on $M=\binom{k}{2}$ edge
variables. Choose $k-a$ outside vertices as $J$, put all edges
within $J$ and no others in $G$. In the $a$-clique test there
is a copy of $K_k$, whereas in the one-vertex test this graph
is a clique on $k-a+1\le k-1$ vertices together with isolates.
It follows that $X_j(r)$ misses a face of the boundary.

That face extends to some facet of $D_k$, and the facet is also
missing. The sum of the facets is the unique nonzero cycle in
degree $M-1$ over $\F$. Indeed each codimension-one intersection
of two facets is contained in exactly those two, so all facet
coefficients must agree, and no higher faces occur. Therefore the
class of this cycle cannot come from $X_j(r)$.
\end{proof}

\begin{lemma}\label{lem:lastclique}
If $b=k-1\ge2$ is a power of two and $r\ge1$, then
$X_h(r)\hookrightarrow X_0(r)$ induces the zero map on homology.
\end{lemma}
\begin{proof}
Any attachment creates a clique of order $k$ in the final layer.
With no attachments one tests the disjoint union $G\sqcup K_{k-1}$.
Rejection implies rejection of the subgraph $G$. Thus the layer
map factors as
\[
 X_h(r)\hookrightarrow D_r\xrightarrow{\ \iota_r\ }D_{r+1}=X_0(r),
\]
where the last vertex is isolated. Apply Lemma~\ref{lem:leaf}.
\end{proof}

\begin{example}[Why the first arrow need only be an inclusion]
Let $P$ require both a clique of order eight and chromatic number
at least nine. This is homomorphism-increasing with $k=9$.
For $r=15$ take the complete join $G=C_5*C_5*C_5$. Its chromatic
number is nine and its clique number is six, since both parameters
add on complete joins and equal three and two on the five-cycle,
respectively. Thus $G$ is rejected. The graph $G\sqcup K_8$ is
accepted. In particular for $b=8$ the final layer is strictly
smaller than $D_r$. This example explains why the proof uses the
vanishing map even when the homology of the final layer itself
is unknown.
\end{example}

\section{One block suffices at every order}\label{sec:inductivecore}

\begin{theorem}[Single-block certificate]\label{thm:blockcertificate}
For every homomorphism-increasing property nonconstant at order
$n$, there is a power of two $b$ with
\[
          2\le b\le n,\qquad b\ge n/3,\qquad
          \beta(\mathcal B_b(P;n-b))>0 .
\]
One may choose $b$ as a function of $n$ and the first accepted
clique order $k$ alone.
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{thm:blockcertificate} and
\ref{thm:core}]
We prove the certificate by strong induction on $n$ simultaneously
for all properties. At each order Theorem~\ref{thm:smith} gives
$\beta(D_n)>0$ from the certificate, and Proposition~\ref{prop:dt}
gives the decision-tree assertion. Thus the induction hypothesis
at a smaller order includes the nonvanishing of the original
complex. The extension construction in Section~\ref{sec:core}
allows us to work with global properties.

If $k=2$ the only rejected edge set is empty, so the orbit
complex consists of the empty face. If $n=k$, exactly the
complete graph is accepted, so the orbit complex is the boundary
of the simplex on all edge orbits. Each complex has nonzero
homology, including when there is a single orbit. Use the largest
power of two at most $n$ in both cases. It exceeds $n/2$.
This includes the initial order $n=2$.

Suppose $n>k\ge3$. Let $L$ be the unique power of two satisfying
\[
                         L<k\le2L .
\]
We describe the choices of $b$ by separating three ranges. At
each choice $r=n-b$ and $h=\log_2 b$. We will contradict the
consequence of acyclicity of the orbit complex that every arrow
in \eqref{eq:layers} induces an isomorphism, including every
composite of successive arrows.

\medskip
\noindent\textbf{Range I. A block reaching the threshold with enough
outside vertices.}
Suppose $n\ge 2L+k-1$. Choose the largest power of two
$b\le n-k+1$. Then $b\ge 2L\ge k$ and $r+1\ge k$. The final
layer is void, but $X_0(r)=D_{r+1}$ has nonzero homology by
induction since $r+1<n$. Thus the extreme layers cannot have
isomorphic homology. Moreover $n-k+1<2b$, giving
$n<2b+k-1<3b$.

\medskip
\noindent\textbf{Range II. A block just below the threshold.}
Assume $n<2L+k-1$, $k=L+1$ and $n\ge2L$. Use $b=L$.
Then $r+1=n-L+1\ge k$, so induction again gives nonvanishing
at the bottom. Lemma~\ref{lem:lastclique} says that the map
from the final layer into this bottom layer is zero on homology.
It cannot be an isomorphism. Here $n<3L=3b$.

\medskip
\noindent\textbf{Range III. An intermediate clique size.}
In the remaining cases set
\[
 a=\begin{cases}
 L & k\ge L+2,\\
 L/2 & k=L+1 .
 \end{cases}
\]
This gives a power of two with $a\ge2$, $2\le k-a$,
$k\le2a+1$, and $n<k+2a$. Indeed in the second line
$n<2L$ by exclusion of Range II, so $L=2$ would contradict
$n>k=3$. In the first line we use the exclusion of Range I.
Choose the block by
\[
 b=\begin{cases}
 a & n<k+a,\\
 2a & k+a\le n<k+2a .
 \end{cases}
\]
Both choices give $k-a\le r\le k-1$. In the first line
$n\le k+a-1\le3a$. In the second
$n\le k+2a-1\le4a=2b$. The required lower bound on the
block size follows in each case.

Take $j=\log_2 a$, so $1\le j\le h$. If $r=k-1$ then
Lemma~\ref{lem:missboundary} prevents the composite from $X_j(r)$
to $X_0(r)$ from inducing an isomorphism. If $r\le k-2$ then
$X_0(r)=D_{r+1}$ is an acyclic simplex, since
$2\le r<r+1<k$. By Proposition~\ref{prop:attachment} the layer
$X_j(r)$ has the shifted homology of $D_r(P_a)$. The first
accepted clique for $P_a$ has order $k-a$ between two and $r$,
so this new property is nonconstant at order $r$. Induction at
$r<n$ gives nonzero homology there. The two layers therefore
have different homology also in this last case.

These ranges exhaust the possibilities. The orbit complex of
the indicated block has nonzero homology in every case, proving
the induction and both theorems.
\end{proof}

\subsection{Tracing the choices}
The selection rule acts only on the first accepted clique size and
the order. The following instances exhibit the changes of mechanism.
The column headed $a$ indicates the layer clique used in the
obstruction, including the final clique in the first two ranges.
\begin{center}
\begin{tabular}{rrrrrl}
\hline
$n$ & $k$ & $b$ & $r$ & $a$ & Reason\\
\hline
4 & 3 & 2 & 2 & 2 & Zero map into $D_3$\\
6 & 5 & 2 & 4 & 2 & Missing boundary class\\
9 & 5 & 4 & 5 & 4 & Zero map into $D_6$\\
10 & 6 & 8 & 2 & 4 & Shift from order two\\
12 & 6 & 8 & 4 & 4 & Shift from order four\\
13 & 6 & 8 & 5 & 8 & Void final layer\\
\hline
\end{tabular}
\end{center}

For instance, with $n=10$ and $k=6$ the outside set consists
of two vertices. After selecting two internal levels of the
eight-vertex block, the replacement clique has size four.
The outside property $P_4$ then accepts precisely graphs with at
least one edge. Its rejected complex at order two consists only
of the empty face, so the shifted layer has nonzero homology in
degree two. The bottom layer is a full simplex and the final one
void. Thus looking only at the extreme groups would give no
obstruction in this example.

For $k=5$ and $n=9$ the block instead has size four. The
bottom layer is $D_6$. The auxiliary property at the final
layer would have first accepted clique order one, outside the
range of Proposition~\ref{prop:attachment}. Here the zero map
of Lemma~\ref{lem:lastclique} replaces the shift calculation.
The target group is nonzero by induction at order six.

It is worth distinguishing the two uses of homomorphisms in
the induction. Within a block they identify graphs with the same
number of selected levels and thereby make the exterior change
of basis possible. In the smaller outside problem they give
both the clique threshold and the graph maps needed to remove
irregular outside edges. The proof of the single-block certificate
allows these latter arguments to be performed on an extension of
the original test. Thus any other increasing property with the
same answers on all invariant graphs for the chosen block has
exactly the same orbit complex and inherits its obstruction.

\section{How many inputs require the last query?}\label{sec:mass}

The nonvanishing theorem guarantees at least one full-depth path.
We now count full-depth inputs. The property of containing an edge
is homomorphism-increasing and a tree that stops on the first edge
has just two full-depth inputs. In contrast, fixing the first
accepted clique at any order $k\ge3$ forces exponentially many such
inputs as the number of vertices grows.

The estimates are uniform in the property once $k$ is specified.
Write
\[
             a=2^\ell<k\le 2a,\qquad \ell\ge1 .
\]
As before, $D_n$ is the rejection complex, and $\beta$ counts total
reduced Betti number over $\F$, including the empty-face convention.
We take trees without repeated queries along a path. The same
conclusions about the number of distinct pairs queried hold after
putting back repetitions.

\begin{theorem}[Uniform growth at fixed threshold]\label{thm:mass}
Suppose $P$ is homomorphism-increasing at order $n$, nonconstant,
and its least accepted clique with isolates has order $k\ge3$.
Then
\[
 \beta(D_n)\ \ge\
 (\ell+1)^{\,\max\{0,\,\lfloor n/(4a)\rfloor-(2a-2)\}} .
\]
Every deterministic decision tree has at least this many distinct
rejecting inputs and at least this many distinct accepting inputs
requiring all $\binom n2$ edge queries. In particular the bound is
$2^{\Omega_k(n)}$ at fixed $k$. At $n$ divisible by $4a$ one can
replace the exponent by $n/(4a)$.
\end{theorem}

The least accepted clique with isolates refers to the least $i$
for which $K_i$ together with $n-i$ isolated vertices is accepted.
On extending the property by upward closure as in
Section~\ref{sec:core}, this is exactly the first accepted clique
of the extension. Indeed $K_i$ is equivalent under homomorphisms
to its padding whenever $i\ge1$. The theorem therefore makes no
uniformity assumption from one order to another.

\subsection{A certificate consisting of two graphs}
The main counting argument makes no use of homomorphism closure.
It asks for the values on just two graphs of a fixed order,
besides the usual assumptions of symmetry and monotonicity.
For $a$ dividing $b$, denote by $T_a(b)$ the complete $a$-partite
graph with all parts of size $b/a$.

\begin{theorem}[Several independent blocks]\label{thm:many}
Let $a=2^\ell$ with $\ell\ge1$ and take positive integers
$h_1,\ldots,h_p$ with $h_i\ge\ell+1$. Put
\[
 b_i=2^{h_i},\qquad n=\sum_{i=1}^p b_i,\qquad
 B=\prod_{i=1}^p\binom{h_i-1}{\ell}.
\]
Let $P$ be an isomorphism-invariant increasing property on $[n]$.
Suppose it accepts a $2a$-clique with all other vertices isolated
and rejects the single graph
\[
                  U=\coprod_{i=1}^p T_a(b_i).
\]
Then $\beta_{\ge p\ell}(D_n)\ge B$. In particular $P$ is evasive.
There are at least $B$ rejecting full-depth inputs with at least
$p\ell$ edges, each paired with an accepting full-depth input
having one more edge.
\end{theorem}

The accepted graph can have bounded size after isolates are deleted.
The rejected graph can use every vertex, but its chromatic number
is $a$. We need rejection only of this particular union. For example,
there is no requirement that every bipartite graph be rejected
when $a=2$.

\begin{proof}
Partition the labelled vertices into blocks of the indicated sizes.
Act on each block by the full automorphism group of its complete
rooted binary tree, independently from the other blocks. The
direct product is a 2-group. Its edge orbits are of two types.
Within a block they are the $h_i$ levels of the tree. Between
two blocks the whole rectangle is a single orbit because the two
actions are independent and transitive. Let $Y$ be the complex
of rejected orbit selections.

In block $i$, selecting $j_i$ levels produces a graph with a
$2^{j_i}$-clique and a proper colouring with $2^{j_i}$ equal
colour classes. For the equal sizes, colour a leaf by its bits
at the selected levels. Adjacent leaves have different selected
bits at their first disagreement, and each word in the selected
positions occurs equally often. A clique is obtained by fixing
all unselected bits. This proof also handles $j_i=0$.

First restrict to the internal orbit vertices, without any of
the rectangles. The induced complex is exactly
\begin{equation}\label{eq:truncatedjoin}
 Y_0=\{(S_1,\ldots,S_p):S_i\subseteq[h_i],\
                               |S_i|\le\ell\text{ for every }i\}.
\end{equation}
If $|S_i|>\ell$ then the $i$th block contains a $2a$-clique, forcing
acceptance. In the opposite direction refine the equal colour
classes in every block to exactly $a$ equal parts. This is possible
because the sizes are powers of two and $j_i\le\ell$. The graph
is then a subgraph of a relabelling of $U$, forcing rejection.

Every face having exactly $\ell$ choices in each block is maximal
even in $Y$. Indeed, a further internal level produces the forbidden
clique. A rectangle joins two $a$-cliques and hence also produces
a $2a$-clique. This is the step that prevents extra orbits from
destroying the classes we are about to count.

For each $i$ distinguish the last level $h_i$. For every $\ell$-set
$S_i\subseteq[h_i-1]$ let $z_i(S_i)$ be the sum of all the
$\ell$-subsets of $S_i\cup\{h_i\}$, regarded as faces in block $i$.
Its boundary vanishes because each subface of size $\ell-1$ occurs
twice. This includes the augmented boundary when $\ell=1$.
Form a chain in $Y_0$ by choosing one face from each $z_i(S_i)$,
taking their union and adding over all choices. Every boundary
deletes an orbit in just one block, so the sum is a cycle in
cardinality degree $p\ell$.

There are $B$ cycles. Their projections onto the coordinates of
faces avoiding \emph{all} distinguished levels are distinct unit
vectors when restricted to degree $p\ell$ internal faces, namely
the faces $(S_1,\ldots,S_p)$. No boundary in $Y$ can involve one
of those coordinates because those faces are maximal. Consequently
the classes are independent even in $Y$. This argument needs no
retraction from the full complex onto \eqref{eq:truncatedjoin}.
Applying the tail inequality of Theorem~\ref{thm:smith} and then
Proposition~\ref{prop:dt} proves the claims.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\i in {0/1,6/2}{
 \begin{scope}[shift={(\x,0)}]
 \draw[ink,rounded corners] (-.45,-.45) rectangle (4.05,1.95);
 \foreach \t in {0,1,2,3}{
 \draw[sea,thick] (0,\t*.5)--(3.6,\t*.5);
 \fill[ink] (0,\t*.5) circle (2.4pt);
 \fill[ink] (3.6,\t*.5) circle (2.4pt);
 }
 \node at (1.8,-.86) {Block $\i$};
 \end{scope}}
\draw[ink,densely dotted,thick] (4.06,.75)--(5.54,.75);
\node[above] at (4.8,.87) {$+$};
\node[align=center] at (4.8,2.55) {One rectangle would join two edges to a $K_4$};
\end{tikzpicture}
\caption{Two blocks of eight, with one internal level selected
in each. The picture shows the sibling levels. Every other choice
of a single level per block also supplies an edge in each block.
The dotted connection denotes the option of adding all 64 cross
edges in one orbit.}
\label{fig:two}
\end{figure}

\subsection{Carrying a bound to all orders}
For a homomorphism-increasing property the hypotheses on $U$ and
the padded clique are automatic when $a<k\le2a$. All components of
$U$ map to the same $K_a$, whereas $K_k$ embeds in $K_{2a}$.
Consequently even the smallest admissible blocks, of size $2a$,
give nonvanishing at every multiple of $2a$. For a large count use
blocks of size $4a$, for which the binomial coefficient is $\ell+1$.

\begin{lemma}[Transport along an arithmetic progression]\label{lem:carry}
For a homomorphism-increasing property with first accepted clique
$k$, any power of two $b\ge k$ and $s\ge1$ satisfy
\[
                    \beta(D_{s+b-1})\ge\beta(D_s).
\]
\end{lemma}
\begin{proof}
Take the $b$-block action with $s-1$ outside vertices. Its bottom
layer is $D_s$ and its last layer is void. By
Corollary~\ref{cor:coreendpoints} the orbit complex has total Betti
number at least that of $D_s$. Apply Theorem~\ref{thm:smith}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mass}]
Use the extension to all orders. Set $d=2a-1$ and
$u=\lfloor n/(4a)\rfloor$. Since $d$ is odd, the $d$ consecutive
integers $u-d+1,\ldots,u$ include exactly one $p$ with
$4ap\equiv n\pmod d$. If $u-d+1\ge1$, use Theorem~\ref{thm:many}
at $4ap$ with $p$ equal blocks, and then apply Lemma~\ref{lem:carry}
exactly $(n-4ap)/d$ times. The result is at least
$(\ell+1)^p\ge(\ell+1)^{u-d+1}$. Otherwise use
Theorem~\ref{thm:core} to get one. At an exact multiple of $4a$
the multi-block bound applies directly. Proposition~\ref{prop:dt}
translates each estimate into the two input counts.
\end{proof}

More generally, for any fixed integer $j\ge1$ the same argument
with block size $2^ja$ gives a bound with base
$\binom{\ell+j-1}{\ell}$ and exponent at least
$\lfloor n/(2^ja)\rfloor-(2a-2)$ when positive. One can mix
sizes at a starting order to avoid unnecessary loss. For example,
at $n=4ap+2a$ with $p\ge1$ use $p$ blocks of size $4a$ and
one of size $2a$. This still gives $(\ell+1)^p$, now in the tail
beginning at degree $(p+1)\ell$.

\subsection{What two test values can certify}
Take $a=2$, $n=8p$, and consider the property of containing
$K_4$ or a connected graph of order greater than eight from some
given list. It accepts the padded $K_4$ and rejects $p$ disjoint
copies of $K_{4,4}$, so at least $2^p$ inputs of each answer
force all queries. The list can include the path on nine vertices,
in which case there is a homomorphism from an accepted graph to a
rejected single edge with isolates. The test works even with
arbitrarily many further increasing conditions as long as the two
sample values are kept. In particular this numerical result does
not require any comparison of the answers on two different orders.

The same reasoning admits unequal component sizes. If every
additional connected witness has more vertices than the largest
block, it cannot enter the disjoint union in Theorem~\ref{thm:many}.
Alternatively a smaller witness of chromatic number greater than
$a$ is also excluded. These two tests can be used together even
when neither alone excludes the entire list.

\section{A recurrence at one more than a power of two}\label{sec:renew}

The estimate in Theorem~\ref{thm:mass} leaves a loss of order
$k$ in the exponent when passing between residues. For certain
thresholds we can remove that loss. The new argument retains
both endpoint contributions of a single block. Their meaning
requires a change of property during the recursion.

\subsection{Changing the predicate at the last layer}
Suppose $a=2^\ell\ge2$ and $k=a+1$. On all finite graphs put
\[
                 P^+(G)=P(G\sqcup K_a).
\]
This test is homomorphism-increasing, since a homomorphism on the
first component extends by the identity on the second. Its least
accepted clique still has order $a+1$. For $i\le a$ the union
$K_i\sqcup K_a$ maps to $K_a$, whereas $K_{a+1}$ suffices for
acceptance. Also $(P^+)^+=P^+$ since two disjoint $a$-cliques
map to one and conversely.

The distinction between $P$ and $P^+$ is important. For $a\ge4$
consider the property of receiving a homomorphism from
$K_a\sqcup H$, where $H$ is triangle-free of chromatic number
$a+1$. Such graphs $H$ exist by Mycielski's construction
\cite{MMyc}. The threshold is $a+1$, but $H$ itself is rejected
because it contains no $K_a$, and $H\sqcup K_a$ is accepted.
A proof identifying the final layer with $D_r(P)$ for all
homomorphism-increasing properties would lose this example.
One needs a lower bound uniform over the two predicates.

\begin{proposition}\label{prop:renew}
For $r\ge1$ one has
\[
 \beta(D_{r+a}(P))\ \ge\
       \beta(D_{r+1}(P))+\beta(D_r(P^+)).
\]
\end{proposition}
\begin{proof}
Take the block of size $a$. Its final layer has no attachments,
since even one attachment to $K_a$ gives an accepted clique.
On the outside edges this layer is exactly $D_r(P^+)$. Its
inclusion into the bottom layer has zero homology map by
Lemma~\ref{lem:lastclique}. The assertion follows from
Corollary~\ref{cor:coreendpoints}.
\end{proof}

\begin{theorem}\label{thm:renew}
Define $b_s=1$ for $a+1\le s\le2a$, and recursively put
\[
 b_s=b_{s-a+1}+b_{s-a}\qquad(s\ge2a+1).
\]
For every $P$ with threshold $a+1$ as above and every $s\ge a+1$,
\[
 \beta(D_s(P))\ge b_s
 \ \ge\ \lambda_a^{s-2a},\qquad
                  \lambda_a^a=\lambda_a+1,\quad\lambda_a>1 .
\]
In particular $\beta(D_s(P))\ge 2^{s/a-2}$ for $s\ge2a$.
\end{theorem}
\begin{proof}
The initial values follow from Theorem~\ref{thm:core}. Induct
simultaneously on all properties of this threshold and apply
Proposition~\ref{prop:renew}. The smaller indices are at least
$a+1$ in the recursive range, so the change of property is legitimate.
The function $x^a-x-1$ increases strictly on $[1,\infty)$ and
changes sign there. The geometric sequence $\lambda_a^{s-2a}$
satisfies the same recurrence exactly and is at most one on the
initial interval. Induction proves the second inequality.
Finally $\lambda_a^a>2$ gives the stated elementary estimate.
\end{proof}

In particular the exponent grows at least linearly in $s/a$
even along sequences of increasing thresholds of this form.
At $a=2$ the sequence begins $1,1,2,3,5,8$ at orders starting
with three. There is more information at that threshold because
a transposition has only one internal orbit.

\subsection{The distribution of homology at threshold three}

For any $P$ with $k=3$ we have $P^+=P$. If $G$ has an edge,
$G\sqcup K_2$ maps back into $G$. If $G$ has no edge the union
is rejected as it maps to $K_2$. For an indeterminate $z$ put
\[
 B_s(z)=\sum_d\beta_d(D_s)z^d.
\]
For polynomials $A,C$ with real coefficients write $A\succeq C$
if each sum of coefficients in degrees at least $t$ is at least
as large for $A$ as for $C$, for every $t\ge0$. This order is
preserved by addition and by multiplication by $z$, since the
tail at zero also controls the total.

\begin{theorem}[A graded Fibonacci bound]\label{thm:fib}
For each homomorphism-increasing property with $k=3$ and $s\ge3$,
\[
 B_s(z)\succeq z^2\sum_{j=0}^{\lfloor(s-3)/2\rfloor}
                        \binom{s-3-j}{j}z^j .
\]
Hence, for each $t\ge0$, there are at least
$\sum_{j\ge t}\binom{s-3-j}{j}$ full-depth rejecting inputs
with at least $t+2$ edges, where the sum ends at
$\lfloor(s-3)/2\rfloor$. The same count holds for accepting
inputs with at least $t+3$ edges.
\end{theorem}
\begin{proof}
Use the transposition on two vertices at order $s\ge4$.
Its orbit complex has a single mapping cone for the map
$D_{s-2}\to D_{s-1}$ adding an isolated vertex. This map is zero
on homology by Lemma~\ref{lem:leaf}. The exact sequence of the
cone therefore gives its Betti polynomial as
$B_{s-1}(z)+zB_{s-2}(z)$. Theorem~\ref{thm:smith} yields
\[
                B_s(z)\succeq B_{s-1}(z)+z B_{s-2}(z).
\]
Now $B_2=0$ and $B_3=z^2$ since at order three just the full
triangle is accepted. The polynomial on the right in the theorem
counts words of steps of lengths one and two totalling $s-3$,
with a factor $z$ per double step and overall factor $z^2$.
With $j$ double steps there are $s-3-j$ positions, of which $j$
are chosen for the double steps. Partitioning by the final step
proves the required recurrence, with initial values $z^2$ at both
three and four. Apply Proposition~\ref{prop:dt} to the tails.
\end{proof}

For example, at order $11$ the comparison polynomial is
\[
 z^2(1+7z+15z^2+10z^3+z^4).
\]
It forces at least 34 rejecting inputs at full depth and, among
them, at least 11 with five or more edges. The assertion concerns
tails. It would be unjustified to conclude that exactly five edges
occur on at least ten such paths. The Smith inequality permits
homology to move to higher degrees in passing back to the original
complex.

The same estimate gives a distributional statement without any
choice of adversary. For a graph drawn with independent edge
probability $p\in[1/2,1)$ put $z=p/(1-p)$ and $M=\binom s2$.
Then the probability of requiring every query is at least
\[
 (1-p)^{M-1}z^2
     \sum_{j=0}^{\lfloor(s-3)/2\rfloor}\binom{s-3-j}{j}z^j .
\]
Indeed a polynomial evaluated at $z\ge1$ is its total coefficient
sum plus the sum of its tails at $t\ge1$ multiplied by
$z^t-z^{t-1}$. Use the tail comparison and \eqref{eq:tprob}.
Even at $p=1/2$ this lower bound can be very small. An exponential
number of full-depth inputs among $2^M$ labelled graphs by itself
does not imply a quadratic expected query lower bound.

\section{Switching an internal orbit for a matching}\label{sec:mswitch}

We now drop the homomorphism hypothesis. Throughout this section
$P$ is an increasing isomorphism-invariant graph property at a
\emph{single} order $n$. Let $\Delta$ denote its rejection complex
on $[n]$. Our object is to control the homology of $\Delta$ by
comparing the answers to $P$ on two small sets of inputs. A
comparison within a fixed order is important here, since there need
be no preferred value of $P$ on smaller graphs.

Fix a set $B$ of $b=2^h$ vertices, $h\ge1$, with $b\le n$, and
write $R$ for its complement. Label the vertices of $B$ by words of
length $h$ in two letters. Use the binary tree action from the proof
of Theorem~\ref{thm:core}. Denote its edge orbits inside $B$ by
$e_1,\ldots,e_h$, numbered \emph{from the bottom}. In particular
$e_1$ is the perfect matching of sibling leaves. We use the same
symbols for these orbits as variables in an orbit complex and as
basis elements of its chain model.

For $S\subseteq [h]$, a graph $G$ on $R$ and a subset $J\subseteq R$,
let $W_S(G,J)$ be the graph with the following edge sets.
\begin{itemize}
\item The edges in $R$ are the edges of $G$.
\item The edges in $B$ comprise precisely the orbits $e_i$ with
$i\in S$.
\item Every vertex in $J$ sees all of $B$. Every vertex in
$R\setminus J$ sees none of $B$.
\end{itemize}
The last condition says that $B$ is a \emph{module}. Its internal
graph is vertex-transitive under the tree action. Define
\[
 X_S=\{(G,J):P(W_S(G,J))=0\}.
\]
These are complexes in the common variables $\binom R2\sqcup R$,
with the second set encoding attachments to $B$. We allow void
complexes. The reverse inclusions $X_T\subseteq X_S$ for $S\subseteq T$
are automatic. In general two sets of equal cardinality may have
different complexes. For example, when $h=2$ the two single levels
give $2K_2$ and $K_{2,2}$, distinguished by the increasing test
for the existence of a vertex of degree at least two when there are
no outside vertices.

\subsection{A comparison which survives loss of homomorphism invariance}

\begin{lemma}\label{lem:mslide}
Suppose $1\notin S$ and $i\in S$. Then
\[
 X_S\ \subseteq\ X_{(S\setminus\{i\})\cup\{1\}} .
\]
The comparison uses the same outside graph and the same attachment
set on both sides.
\end{lemma}

\begin{proof}
Mark the positions in a leaf address in order from the root
to the leaves by a zero or a one, according as the orbit for
that position is absent or present. Thus the rightmost position
corresponds to $e_1$. Two leaves are adjacent precisely when their
first difference has a mark one.

Consider replacing adjacent marks $10$ by $01$. In the new graph,
permute all leaves by interchanging the two bit coordinates in
question. Every edge of the new graph becomes an edge of the old
one. Indeed, an edge whose first difference precedes both positions
is unaffected in its first difference. If its first difference
follows both positions, its two endpoints agreed in both positions
and still do. In the remaining case it must first differ at the
second position of the pair, since the first position now has mark
zero. It will then first differ at the first position after the
interchange. Outside edges and the uniform attachments are unchanged.
This proves subgraph containment up to isomorphism.

Slide the rightmost mark one to the bottom, then the preceding one
to the position vacated by that mark, and continue up to the one
at $i$. Every slide is a succession of the adjacent replacements
just verified. Only position $i$ and the bottom position change
in the final string. Downward closure of rejection and invariance
under relabelling prove the lemma.
\end{proof}

The permutation in this proof matters. A literal containment of
the two edge sets on the given labelling would usually fail, since
distinct edge orbits are disjoint. The comparison has the form of
a shift toward one distinguished element. For background on shifted
complexes and changes of exterior coordinates see \cite{MKalai}.
Here we only need the displayed replacement, with all the outside
data retained.

\subsection{A lower bound with separate contributions from the layers}

Put
\[
 L_S=X_{S\cup\{1\}},\qquad U_S=X_S,\qquad
 \iota_S:L_S\hookrightarrow U_S\qquad(S\subseteq\{2,\ldots,h\}).
\]
Write $H_j(U_S,L_S)$ for the homology of the quotient of the
two augmented chain complexes, still in face-cardinality grading.
Let $\Gamma$ denote the orbit complex of $\Delta$ for the tree
action. Thus a face of $\Gamma$ specifies a collection of internal
orbits and an outside face in the corresponding $X_S$.

\begin{theorem}[Matching switch]\label{thm:mswitch}
For every $d$ there is a vector space isomorphism
\[
 H_d(\Gamma)\ \cong\
 \bigoplus_{S\subseteq\{2,\ldots,h\}}
 H_{d-|S|}(U_S,L_S).
\]
In particular, for every integer $t$ one has
\begin{equation}\label{eq:mtail}
 \beta_{\ge t}(\Delta)\ \ge\
 \sum_{S\subseteq\{2,\ldots,h\}}
      \sum_{j\ge t-|S|}\dim_{\F} H_j(U_S,L_S).
\end{equation}
Acyclicity of $\Delta$ would force \emph{every} $\iota_S$ to
induce an isomorphism on homology.
\end{theorem}

\begin{proof}
Embed the chain space of the orbit complex in the exterior algebra
on $e_1,\ldots,e_h$ tensored with the augmented chain space of the
outside simplex. A face basis gives the subspace
\[
 C(\Gamma)=\bigoplus_{T\subseteq[h]}e_T C(X_T),
 \qquad e_T=\bigwedge_{i\in T}e_i .
\]
In characteristic two there are no orientation signs and each
generator has square zero. Put $f_i=e_i+e_1$ for $i>1$, and write
$f_S=\bigwedge_{i\in S}f_i$ for $S$ not containing $1$. Then
\[
 f_S=e_S+\sum_{i\in S}e_1 e_{S\setminus\{i\}},
 \qquad e_1 f_S=e_1 e_S .
\]
For any outside face in $C(X_S)$, each new term on the right is
allowed by Lemma~\ref{lem:mslide}. Hence the substitution preserves
the subspace of chains. It is its own inverse, so it gives a basis
of the chain space.

On the ambient tensor product the boundary is the sum of the outside
boundary and contraction on the exterior algebra by the covector that
takes value one on every $e_i$. Contraction kills $f_i$ and takes
$e_1 f_S$ to $f_S$. Thus each space
\[
 f_S C(U_S)\ \oplus\ e_1 f_S C(L_S)
\]
is a subcomplex. On the second summand the internal boundary uses
precisely $\iota_S$. After shifting down by $|S|$ this is the cone
of the inclusion of the two chain complexes. For clarity, projection
to $C(U_S)/C(L_S)$ on the first summand and zero on the second
is a chain surjection. Its kernel is the cone of the identity of
$C(L_S)$, contracted by moving the first copy to the second and
sending the second to zero. This verifies the relative description
when either or both complexes are void as well. Summing gives the
isomorphism. Apply Theorem~\ref{thm:smith} to get \eqref{eq:mtail}
and the relative exact sequence for the last assertion.
\end{proof}

For instance, when $h=2$ there are exactly two summands,
\[
 H_d(X_\varnothing,X_{\{1\}})\quad\text{and}\quad
 H_{d-1}(X_{\{2\}},X_{\{1,2\}}).
\]
The second summand compares a complete bipartite block with a
complete graph. The two comparisons cannot cancel one another even
if their Euler characteristics have opposite signs. Thus the maps retain information that may be lost in an alternating count.

There is also a useful dimension formula. Let $a_{S,j}$ be the rank
of $H_j(\iota_S)$, and use zero for indices outside the range.
Exactness gives
\begin{align*}
 \dim H_j(U_S,L_S)
 &=\dim H_j(U_S)-a_{S,j}\\
 &\quad+\dim H_{j-1}(L_S)-a_{S,j-1}.
\end{align*}
In particular if some $H_j(\iota_S)$ vanishes, the corresponding
comparison contributes at least $\dim H_j(U_S)$ to the tail starting
in degree $j+|S|$. The next step forces this vanishing using just
one more edge.

\subsection{Adding one outside variable}

Identify an outside face $(G,J)$ with the graph $A(G,J)$ on
$R\cup\{v\}$ formed by adding a marked vertex $v$ with neighbourhood
$J$. The outside variables are precisely the edges of this graph.
Set $m=|R|+1=n-b+1$.

\begin{proposition}[Cone test]\label{prop:mcone}
Fix $S\subseteq\{2,\ldots,h\}$. Suppose some outside variable $a$
satisfies
\[
              \sigma\in L_S\quad\Longrightarrow\quad
                         \sigma\cup\{a\}\in U_S .
\]
Then $H_*(\iota_S)=0$ and
\[
 \beta_{\ge t}(\Delta)\ge
 \beta_{\ge t-|S|}(U_S)+
 \beta_{\ge t-|S|-1}(L_S).
\]
In particular, nonzero homology of either of these layers implies
evasiveness of $P$ whenever $P$ is nonconstant.
\end{proposition}
\begin{proof}
If the source is void its homology is zero. Otherwise the cone with
apex $a$ on $L_S$ lies in $U_S$, whether or not $a$ already occurs
in $L_S$. The inclusion factors through its acyclic chain complex.
The dimension formula and Theorem~\ref{thm:mswitch} give the bound,
and Proposition~\ref{prop:dt} gives the query conclusion.
\end{proof}

In this argument $a$ can depend on $S$, but it must work for every
face of that layer. The existence of a separately chosen vertex
for every face would not in general give a cone.

\section{Two families of sampled inputs}\label{sec:msamples}

A set of \emph{false twins} is an independent set of vertices with
identical open neighbourhoods. In the notation just introduced
$W_\varnothing(G,J)$ replaces $v$ in $A(G,J)$ by $b$ false twins.
Write $W_0$ for $W_\varnothing$ and $W_1$ for $W_{\{1\}}$ in this
section only. The latter replaces $v$ by $b/2$ disjoint edges with
the same outside attachments. We will use only the first summand
in the matching switch, so we need not know the values of $P$ on
the other internal configurations.

\begin{theorem}[A single false-twin sample]\label{thm:modules}
Let $P$ be increasing and invariant under relabelling at order $n$.
Suppose $b=2^h$, $h\ge1$, and $m=n-b+1\ge k\ge2$. Assume that
$P$ accepts the graph consisting of $K_k$ and $n-k$ isolated
vertices. Suppose also that on graphs containing a set of $b$
false twins, $P$ agrees with containment of a $k$-clique. Then the
rejection complex $\Delta$ has nonzero homology over $\F$, and
the deterministic adjacency query complexity is $\binom n2$.
More precisely, if $\mathcal K_{m,k}$ is the complex of graphs on
$m$ vertices containing no $K_k$, then for every $t$
\[
 \beta_{\ge t}(\Delta)\ge
 \beta_{\ge t}(\mathcal K_{m,k})+
 \beta_{\ge t-1}(X_{\{1\}}).
\]
\end{theorem}

\begin{proof}
A clique in the first sample uses at most one vertex of $B$.
Contraction to the marked vertex therefore preserves clique number,
and $X_\varnothing=\mathcal K_{m,k}$. By Theorem~\ref{thm:core}
this complex has nonzero homology. The inequalities on $k$ ensure
that both outcomes occur, including when $k=2$.

Choose any $w\in R$. If $W_1(G,J)$ is rejected then it contains
no $k$-clique by monotonicity and the acceptance hypothesis. Neither
does $A(G,J)$, which occurs by choosing one vertex of $B$.
Suppose adjoining $vw$ to $A(G,J)$ creates a $k$-clique. There
are $k-2$ further vertices forming a clique in $G[J]$. Either
endpoint of a matching edge sees all of them. Using both endpoints
in place of $v,w$ gives a $k$-clique in $W_1(G,J)$, a contradiction.
For $k=2$ the matching alone precludes rejection. Thus $a=vw$
works in Proposition~\ref{prop:mcone} at $S=\varnothing$.
\end{proof}

The acceptance hypothesis follows already from the sample if
$m\ge k+1$, since then $n-k\ge b$ and the isolates suffice.
At the boundary $m=k$ one must check acceptance separately for
this argument. Here $\mathcal K_{m,k}$ is the entire boundary of
the simplex on $\binom k2$ edges, giving a contribution at least
one to the tail from degree $\binom k2-1$.

\begin{example}[Additional minimal graphs]\label{ex:mcycle}
Take $k=3$ and $n=5t$ with $t\ge2$. Let $b$ be the largest power
of two at most $n-2$. Then $b>2t$ since $n-2\ge4t$. Accept a
graph if it contains a triangle or contains, as an ordinary
subgraph, one of any specified collection of triangle-free
$n$-vertex graphs of independence number less than $b$. A copy of
any such graph must span the host. Adding edges cannot increase
independence number, so none of these alternatives changes an
answer on the false-twin sample.

Include the graph formed from a five-cycle by replacing each
vertex by $t$ false twins and each cycle edge by a complete
bipartite graph between the corresponding parts. This graph is
triangle-free and has independence number $2t$, since the parts
met by an independent set form an independent set in the cycle.
It is accepted and maps by contraction to a five-cycle with
$n-5$ isolated vertices. That graph is rejected, as its independence
number is $n-3$ and hence at least $b$ when $b\le n-3$. When
$b=n-2$, take just the single blow-up as the collection. The cycle
with isolates cannot contain it, since the blow-up has $5t^2$
edges. Thus in every case the theorem covers examples that violate
homomorphism monotonicity even between graphs of the given order.
\end{example}

\subsection{A general comparison test}

There is a simple way to separate the graph property used in the
smaller complex from the graph property whose queries we count.
Write $M(G,J)$ for $G$ with two new adjacent vertices, both
joined exactly to $J$ outside their pair. For $w\in R$ write
$A_w(G,J)=A(G,J\cup\{w\})$. We will use the implication
\begin{equation}\label{eq:mextension}
 Q(A_w(G,J))=1\quad\Longrightarrow\quad Q(M(G,J))=1 .
\end{equation}
It concerns a property $Q$ defined at all orders, and will often
be proved by extending a colouring in the reverse direction.

\begin{theorem}\label{thm:mcomparison}
Let $Q$ be increasing under homomorphisms, nonconstant at order
$m\ge2$, and satisfy \eqref{eq:mextension} for all $G,J$ at
$|R|=m-1$ and some fixed $w\in R$. Let $P$ be increasing and
isomorphism-invariant at order $n=m+b-1$, with $b$ a power of two
at least two. Assume for every $G,J$ that
\begin{align*}
 P(W_0(G,J))&=Q(W_0(G,J)),\\
 P(W_1(G,J))&\ge Q(W_1(G,J)).
\end{align*}
Then $\Delta$ has nonzero homology and $P$ is evasive. The
tail estimate of Theorem~\ref{thm:modules} holds with
$\mathcal K_{m,k}$ replaced by the rejection complex of $Q$ on
$m$ vertices.
\end{theorem}

\begin{proof}
The maps contracting and including one twin make $W_0(G,J)$
homomorphically equivalent to $A(G,J)$. Likewise $W_1(G,J)$
is equivalent to $M(G,J)$ by mapping the sibling edges to a
single one and including that edge. Hence $X_\varnothing$ is the
rejection complex for $Q$ at order $m$, with nonzero homology
by Theorem~\ref{thm:core}. A face of $X_{\{1\}}$ is rejected by
$Q$ on $M(G,J)$ by the one-sided assumption. Its enlargement by
$vw$ belongs to $X_\varnothing$ by \eqref{eq:mextension}. Now
apply Proposition~\ref{prop:mcone}.
\end{proof}

In fact the implication only needs to be checked for $w\notin J$,
since otherwise $A_w$ embeds in $M$. By relabelling $R$, the
universal condition for one fixed $w$ gives it for every $w$.
The comparison imposes no direct condition on $P$ at inputs having
neither type of module. Of course edge monotonicity and graph
symmetry still apply.

\subsection{Testing graphs by maps from a source}

The clique argument proves \eqref{eq:mextension} for $Q$ testing
clique containment. A different family arises when $Q$ tests
whether $H\to G$ for a fixed graph $H$ with $\chi(H)\le3$.
If $J\ne\varnothing$, then $M$ contains a triangle and receives a
map from $H$ regardless of $w$. If $J=\varnothing$, the added
edge $vw$ makes $v$ a leaf in $A_w$. When $w$ has a neighbour in
$G$, send $v$ to that neighbour and keep $G$ fixed. When $w$ is
isolated, send $v,w$ to the two new endpoints in $M$ and keep
the remaining vertices fixed. In each case $A_w\to M$.

For a general fixed source $H$ one can still check the implication
over all orders by a finite test. If it fails, take a witness with
$H\to A_w$ and $H\not\to M$. Keep in $R$ only the image vertices
in $R$ together with $w$. The restricted $A_w$ still receives
the map, and the restricted $M$ is a subgraph of the old one and
therefore still receives no map. Thus $|R|\le |V(H)|+1$ suffices
for detecting failure. This does not require finding a bound on
the size of any rejecting complex with nonzero homology.

\subsection{An exact target criterion}

Consider instead $Q_T(G)=\mathbf1_{\{G\not\to T\}}$ for a fixed
nonempty finite target $T$. We give a necessary and sufficient
condition for \eqref{eq:mextension} at all orders for this test.
Recall that a finite graph is a core if every endomorphism is an
automorphism \cite{CHN}. Replace $T$ by a homomorphically equivalent
core $C$. For completeness, choose an induced subgraph of minimum
order receiving a map from $T$. A noninjective endomorphism of that
subgraph would give a smaller one by composition, and any bijective
endomorphism of a finite simple graph is an automorphism by counting
edges. This replacement leaves $Q_T$ unchanged.

For an edge $ab$ of $C$, write
\[
 U_{ab}=N_C(a)\cap N_C(b),\qquad
 V_{ab}=\bigcap_{u\in U_{ab}}N_C(u),
\]
where the empty intersection is the entire vertex set. In particular
both $a$ and $b$ lie in $V_{ab}$.

\begin{proposition}\label{prop:mtarget}
The implication \eqref{eq:mextension} holds at all orders for $Q_T$
if and only if
\begin{equation}\label{eq:mdom}
       N_C(c)\cap V_{ab}\ne\varnothing
       \qquad(ab\in E(C),\ c\in V(C)).
\end{equation}
Whenever it fails there is a witness with $G=C$.
\end{proposition}
\begin{proof}
Suppose $M(G,J)\to C$. Let $a,b$ be the images of the two
adjacent new vertices and $c$ the image of $w$. Every vertex of
$J$ maps into $U_{ab}$. Keep the map on $G$ and send $v$ to
any vertex in $N_C(c)\cap V_{ab}$. This gives $A_w(G,J)\to C$.

Conversely fix $ab$ and $c$, set $G=C$, take $J=U_{ab}$ and
$w=c$. The identity map extends to $M$ by using $a,b$. Under
\eqref{eq:mextension}, $A_w$ maps to $C$. Its restriction to $G$
is an automorphism, so composition with the inverse makes that
restriction the identity. Now the image of $v$ belongs to the
required intersection.
\end{proof}

Thus, once a finite core has been found, only neighbourhoods and
their intersections have to be examined. For example, a triangle-free
target with at least one edge has a triangle-free core without
isolates. Every $U_{ab}$ is empty and \eqref{eq:mdom} follows.
A complete graph of size at least two also satisfies the condition,
since $a,b\in V_{ab}$ and every $c$ sees at least one of them.
More generally the condition is sufficient on the original target
without taking a core, by the first half of the proof.

The condition is not automatic. Let $T$ be the disjoint union of
$K_3$ and a connected triangle-free graph $D$ with chromatic number
four. Take $G=T$, take $J$ to consist of one vertex of $K_3$ and
take $w\in V(D)$. The two other vertices of that triangle allow
$M\to T$. But $A_w$ is connected and contains both a triangle and
a four-chromatic subgraph. Its image cannot lie in either component
of $T$. This example distinguishes the local implication from
homomorphism monotonicity of $Q_T$ itself.

One explicit choice of $D$ uses Mycielski's construction
\cite{MMyc}. For a five-cycle with vertices $u_i$, add independent
vertices $u'_i$ adjacent to the two cycle neighbours of $u_i$ and
one vertex adjacent to all $u'_i$. The graph is connected and
triangle-free. Colour the cycle with three colours, give each copy
its original colour and use a fourth colour on the final vertex.
In a putative three-colouring name the final vertex's colour three.
Recolour each original of colour three by the colour of its copy,
which is not three. These originals were independent, and the
copy sees each original neighbour, so the result would two-colour
the cycle. This proves the asserted chromatic number.

\subsection{Set colourings and subspace assignments}

Fix integers $1\le t\le c$. A set colouring assigns to each vertex
a $t$-element subset of $[c]$, with disjoint sets on adjacent
vertices. A subspace assignment uses $t$-dimensional complex
subspaces of $\mathbb C^c$, with orthogonality on edges for the
standard Hermitian product. Failure of either assignment increases
under graph homomorphisms, since assignments pull back by composition.
The corresponding infima of $c/t$ over feasible pairs are the
fractional chromatic number $\chi_f$ and the projective rank
$\xi_f$ respectively, in the conventions of \cite{MMR}. These
parameters are finite by ordinary colouring.

\begin{proposition}\label{prop:mparameters}
Each fixed assignment failure satisfies \eqref{eq:mextension}.
So do upper threshold tests, strict or weak, for either $\chi_f$
or $\xi_f$. All these tests can be combined with one another and
with the preceding source and target tests satisfying the implication,
using any increasing Boolean function.
\end{proposition}
\begin{proof}
Given a set colouring of $M$, take the union of the two disjoint
$t$-sets at the new adjacent vertices. Each element of the union
is absent from all sets at $J$. Deleting the set at $w$ leaves at
least $t$ elements. Choose $t$ of them for $v$ in $A_w$ and leave
the outside colouring unchanged.

For a subspace assignment let $U$ be the orthogonal direct sum
of the two spaces at the adjacent vertices. This space of dimension
$2t$ is orthogonal to every assignment at $J$. The kernel of
orthogonal projection from $U$ onto the $t$-space at $w$ has
dimension at least $t$. Choose any $t$-space in that kernel for $v$.
In both cases every pair feasible on $M$ is feasible on $A_w$.
The corresponding infima on $A_w$ are therefore at most those
on $M$, also when an infimum is not attained. Finally the vector
of truth values on $A_w$ is coordinatewise at most the vector on
$M$. Applying an increasing Boolean function preserves this order.
\end{proof}

For example, one may test whether a graph contains a particular
clique \emph{or} simultaneously fails a given set colouring and
exceeds a projective rank threshold. Provided the result is
nonconstant on the contracted order, Theorem~\ref{thm:mcomparison}
still permits extra acceptance on the matching sample. The argument
never requires evaluating an infimum by a uniform algorithm.

\subsection{Many different monotone extensions}

The freedom in Theorem~\ref{thm:modules} can be counted. Even when
the first sample is prescribed by the same triangle test, there are
doubly exponentially many distinct choices on the remaining graphs.

\begin{proposition}\label{prop:manyextensions}
For $n=5t$ with $t\ge2$ and $b$ the largest power of two at most
$n-2$, there are at least $2^M-1$ different evasive increasing
graph properties of order $n$ that fail homomorphism monotonicity
and agree with triangle containment on the false-twin sample, where
\[
 M\ \ge\ \frac{2^{5t(t-1)}}{(5t(t-1)+1)(5t)!}.
\]
In particular the number of properties is at least
$2^{\,2^{n^2/5-O(n\log n)}}$ as $t$ tends to infinity.
\end{proposition}

\begin{proof}
Partition the labelled vertices into five parts of size $t$ around
a cycle. Allow only edges between consecutive parts. In this
blow-up fix $t$ vertex-disjoint five-cycles covering all vertices,
using one vertex per part on each cycle. They force the independence
number to be at most $2t<b$ under any permitted additions. There
are $D=5t^2-5t$ remaining possible edges. Take all choices of
exactly $D/2$ of them, an integer since $t(t-1)$ is even.
All resulting graphs are triangle-free, have the same edge count,
and have no isolates. The number $M$ of isomorphism classes is
at least $\binom D{D/2}/(5t)!$, giving the claimed bound since
the largest binomial coefficient is at least the average.

For each nonempty subcollection of the $M$ classes accept triangle
containment or containment of a graph in that subcollection.
These properties agree on the false-twin sample by the independence
bound. They have distinct truth tables, since on the constructed
graphs subgraph containment forces isomorphism by equality of both
orders and edge counts. Each chosen graph maps to the five-cycle
with $n-5$ isolates by contracting its parts. That graph is rejected
by edge count and triangle-freeness. Finally apply
Theorem~\ref{thm:modules}. Taking logarithms of the displayed bound
for $M$ gives the stated asymptotics.
\end{proof}

\section{Comparing only graphs with a large module}\label{sec:mlarge}

The preceding two families allowed one-sided comparisons and used an
extra extension property. A different approach places restrictions
on a larger sample and needs no such extension condition. The
important fact is that the main induction can be applied entirely
to an auxiliary property, with only one fixed complex transferred
back to the given order.

Call an internal graph on $2^h$ vertices a binary tree block if it
is obtained from one vertex by $h$ successive operations, each taking
two copies of the preceding graph and either taking their disjoint
union or adding all cross edges between them. Allow $h=0$. Define
$\mathcal S_n$ to consist of the graphs on $[n]$ admitting a module
of size at least $n/3$ which induces a binary tree block. Every
choice of levels in the tree action gives such an internal graph
when the block is large enough. Conversely the operations defining
a binary tree block determine a labelling by leaves and a choice
of levels giving its edges. This description requires identical
choices on the two child subtrees at each stage.

\begin{theorem}[Local homomorphism comparison]\label{thm:mlocal}
Let $P$ be a nonconstant increasing isomorphism-invariant graph
property of order $n$. Suppose that
\[
 G,H\in\mathcal S_n,\quad G\to H
       \quad\Longrightarrow\quad P(G)\le P(H).
\]
Then its rejection complex has nonzero homology over $\F$, and
$P$ is evasive.
\end{theorem}

\begin{proof}
At any order define $Q(F)=1$ if there exists a graph $G\in
\mathcal S_n$ with $P(G)=1$ and a homomorphism $G\to F$. Composition
makes $Q$ increasing under homomorphisms. On $\mathcal S_n$ the
identity gives $P\le Q$ and the hypothesis gives $Q\le P$.
The complete and edgeless graphs belong to $\mathcal S_n$ by
choosing the largest power of two at most $n$ and taking all or
none of the internal levels. By nonconstancy and edge monotonicity,
$P$ takes opposite values on them. Thus $Q$ is nonconstant at
order $n$.

By Theorem~\ref{thm:blockcertificate}, there is a first tree block
of size at least $n/3$ for which the rejection orbit complex of
$Q$ has nonzero homology. Every invariant graph for that action
belongs to $\mathcal S_n$. Thus the rejection orbit complex of
$P$ for that same action is identical, as an actual complex in the
same orbit variables. Theorem~\ref{thm:smith} gives nonvanishing
before passage to the orbit complex, and Proposition~\ref{prop:dt}
finishes the proof.
\end{proof}

The order of the arguments is significant. The hypothesis is never
applied to two smaller graphs produced by contracting modules.
Only the property $Q$ is evaluated on those graphs. Nor is there
any need for a homomorphism from an accepted nonsampled graph
to have an accepted image. In particular any increasing symmetric
extension of a nonconstant homomorphism-increasing truth table
on this sample has the same evasiveness conclusion.

\subsection{Size of the required sample}

\begin{proposition}\label{prop:msize}
The fraction of the $2^{\binom n2}$ labelled graphs in $\mathcal S_n$
is at most
\[
                 2^{-5n^2/18+O(n\log n)} .
\]
Along $n=3\cdot2^h$ this quadratic exponent is sharp.
\end{proposition}
\begin{proof}
Fix a size $s=2^h$ with $n/3\le s\le n$. Choosing and ordering
the vertices of the block takes at most $n^s$ possibilities.
There are $2^h=s$ choices for the sequence of operations. With
these fixed, there are $\binom{n-s}2$ free edges outside the
module and $n-s$ bits for the attachments. Hence the total count
is at most
\[
 \sum_{\substack{s=2^h\\ n/3\le s\le n}}
       n^s\,s\,2^{\binom{n-s}2+n-s}
 \ \le\ 2^{2n^2/9+O(n\log n)} .
\]
Dividing gives the bound. If $s=n/3$ is a power of two, take a
fixed independent block of that size. Varying all outside edges
and attachments already gives $2^{2n^2/9+O(n)}$ distinct labelled
graphs in the sample.
\end{proof}

The estimate is about the domain on which one compares
homomorphisms. A decision tree does not have advance information
that its input lies in this domain. The theorem forces the full
worst-case depth for a property on \emph{all} labelled graphs.

To see directly that local comparison allows more properties, let
$n=5t$ and consider again the spanning subgraphs of the balanced
five-cycle blow-up. We need one such graph that is contained in no
triangle-free member of $\mathcal S_n$. There is a more direct
construction using the complete blow-up $F$. It is maximal
triangle-free. Indeed two distinct vertices in one part have a
common neighbour, and any two vertices in different nonconsecutive
parts have a common neighbour in the intermediate part. Adding any
absent edge therefore creates a triangle.

Every proper module of $F$ is contained in a single part. To see
this, let $I$ be the set of cycle positions met by a module.
Every position outside $I$ sees all or none of $I$, so $I$ is a
module of the five-cycle. A set of two positions in the cycle
is distinguished by some outside neighbour of exactly one of them.
If three or four positions are chosen, each remaining vertex
has degree two and cannot see all of them, while connectedness
rules out seeing none at every remaining vertex. Thus $I$ is
a singleton or the whole cycle. In the latter case any vertex
outside the module would see vertices in a neighbouring part and
miss those of its own part inside the module, which is impossible.
It follows that every proper module has size at most $t<n/3$.
The whole graph cannot be a binary tree block since $5t$ is not
a power of two.

Accept triangle containment or containment of $F$. On
$\mathcal S_n$ this agrees with triangle containment by maximality
and the absence of the requisite module in $F$. It therefore
satisfies Theorem~\ref{thm:mlocal}, but the contraction onto a
five-cycle with isolates contradicts global homomorphism monotonicity.
This demonstrates the distinction without any counting assumptions
on typical graphs.

\subsection{Two internal graphs per level count}\label{sec:extremes}

One can check a smaller set of comparisons if the first accepted
padded clique is known. We give a version requiring one predetermined
labelled block and at most two internal graphs for each number of
selected levels. It avoids checking all choices of the block and all
ways of identifying it with the leaves of the tree.

For a nonconstant increasing graph property $P$ at order $n$, let
$k$ be the least $i$ for which the padded clique
$C_i=K_i\sqcup(n-i)K_1$ is accepted. Here $k$ is defined by the
answers of $P$, without assuming any closure under graph maps.
Use the choice $b=b(n,k)$ from the proof of
Theorem~\ref{thm:blockcertificate}, and put $r=n-b$ and $h=\log_2 b$.
Fix the first $b$ vertices for the tree, with one labelling by
binary strings throughout. For $0\le j\le h$ put
\[
                 I_j=\{1,\ldots,j\},\qquad
                 U_j^*=\{h-j+1,\ldots,h\}.
\]
These are the bottom and top $j$ levels, respectively. In particular
both sets are empty at $j=0$. Let $\mathcal L$ consist of $C_{k-1}$
and $C_k$ together with the graphs
\[
       W_{I_j}(G,J),\qquad W_{U_j^*}(G,J)
       \quad(0\le j\le h,\ 2^j<k),
\]
for every outside edge set $G$ and attachment set $J$.

\begin{theorem}[A test on a fixed list]\label{thm:fixedlist}
Suppose that $P$ is increasing and isomorphism-invariant and that
its answers on $\mathcal L$ satisfy
\[
       A,B\in\mathcal L,\quad A\to B
                \quad\Longrightarrow\quad P(A)\le P(B).
\]
Then $\beta(D_n(P))>0$ and $P$ is evasive. The list has size at most
\[
                    2+2(h+1)2^{\binom{r+1}{2}} .
\]
\end{theorem}
\begin{proof}
Extend the accepted answers on $\mathcal L$ to all graphs by
upward closure under homomorphisms, obtaining $Q$. By hypothesis
it agrees on the list. The two padded cliques give the first
accepted order $k$ for $Q$, since they are equivalent to their
unpadded cliques. Thus the particular $b$ we chose works for $Q$.

For each fixed $G,J$ and $|S|=j$, the three graphs with internal
selections $I_j,S,U_j^*$ are homomorphically equivalent. Moreover
\[
 P(W_{I_j}(G,J))\le P(W_S(G,J))\le P(W_{U_j^*}(G,J)).
\]
Indeed the adjacent interchange in Lemma~\ref{lem:mslide} moves
a mark down one vacant position and makes a subgraph after
relabelling. Starting at the top configuration, repeated moves
reach any prescribed $S$, by positioning the lowest occupied
mark first and continuing upwards. Continuing to the bottom
configuration gives the other inequality. For $2^j<k$ the two
outer values agree with $Q$ and are equal. Thus the middle answer
also agrees with $Q$. If $2^j\ge k$, the graph contains a clique
of order $k$, forcing acceptance by both properties. This proves
equality of the two orbit complexes. Invoke the single-block
certificate and the Smith inequality.

Finally there are $\binom r2+r=\binom{r+1}2$ outside bits and
at most two specified internal choices per $j$. Including the
two padded cliques gives the bound.
\end{proof}

The bottom and top configurations have simple descriptions. At
the bottom there are $2^{h-j}$ disjoint cliques of order $2^j$.
At the top there is a complete $2^j$-partite graph with classes
of size $2^{h-j}$. These descriptions follow by grouping words
according to their first $h-j$ and first $j$ bits, respectively.
For both samples all attachments are uniform. Thus checking the
hypothesis can be expressed entirely in terms of these two types
of ordinary graphs, without manipulating a group action.

Since $b\ge n/3$, the logarithm to base two of the list size is
at most $2n^2/9+O(n)$. The number of predicate values requested
and the time needed for graph comparisons are separate quantities.
The statement counts predicate values, with no assertion that
testing the homomorphisms between the sampled graphs is easy.
Indeed the list is only a sufficient certificate. A failed
comparison within it would not exhibit a shallow decision tree.

\section{Prescribed absent edges and complete multipartite hosts}
\label{sec:hosts}

A decision tree may know in advance that some pairs are absent.
Even very structured promises of this kind can leave every remaining
pair indispensable in the worst case. We give an exact result for
arbitrary complete multipartite hosts and then use the same argument
to compute coefficients of the multilinear polynomial of a property.

Fix an upward-closed homomorphism property $P$ and a simple graph
$H$, called the host. Let
\[
 D(H)=\{A\subseteq E(H):P((V(H),A))=0\}.
\]
The tree knows $H$. It can query the edges of $H$ in any order.
There is no symmetry assumption on the promised input beyond the
definition of the problem. In particular the part sizes of a
multipartite host need not coincide. As before, if only the order
of $H$ has been specified we use the upward extension to evaluate
smaller graphs.

\begin{lemma}[Deleting one false twin]\label{lem:host}
Suppose $u$ and $v$ are nonadjacent vertices of $H$ with the same
open neighbourhood in $H$. Then
\[
 \beta_{\ge t}(D(H))\ge\beta_{\ge t}(D(H-v))
 \quad(t\ge0),\qquad
 |D(H)|\equiv |D(H-v)|\pmod2 .
\]
The counts include the empty edge set whenever it is rejected.
\end{lemma}
\begin{proof}
The transposition of $u,v$ acts on the edge set of the host.
A fixed spanning subgraph chooses matching incidences at $u$ and
$v$, and there is no edge $uv$ to choose. Its orbit variables
are precisely the edges of $H-v$. Folding $v$ onto $u$ gives a
homomorphism onto the smaller spanning subgraph, which includes
back by the identity. Thus the orbit complex is $D(H-v)$.
Use Theorem~\ref{thm:smith} for the first assertion. For the second,
nonfixed faces occur in pairs.
\end{proof}

There is no assumption here that all input subgraphs have twins.
They typically do not. The transposition is a symmetry of the
set of available queries. Only after taking fixed faces do the
chosen incidences agree. False-twin quotients also occur in
counting induced subgraphs, for instance in Focke and Roth
\cite{RFR}. We use the quotient to compare the homology of two
different query domains.

\begin{theorem}[Exact complexity on a multipartite host]\label{thm:host}
Let $H=K_{s_1,\ldots,s_m}$, with $s_i\ge1$ and $m\ge2$. Let $P$
be homomorphism-increasing on graphs of order $\sum_i s_i$.
If it is nonconstant on the spanning subgraphs of $H$, its
deterministic query complexity with this promise is exactly
\[
             |E(H)|=\sum_{i<j}s_i s_j.
\]
For all $t$ the rejection complex has
$\beta_{\ge t}(D(H))\ge\beta_{\ge t}(D_m)$ for the upward extension.
In particular every total Betti bound for the smaller complete host
gives a full-depth count for the larger promise.
\end{theorem}
\begin{proof}
The extremes of the promise, the empty graph and $H$, give
different answers. The latter is equivalent to $K_m$ by choosing
one representative per part and by colouring with the part names.
The nonempty edgeless graph is equivalent to $K_1$. Thus the
extension is nonconstant on graphs of order $m$. Delete all but
one vertex of each part by Lemma~\ref{lem:host}. This proves the
tail estimates. Apply Theorem~\ref{thm:core} at $m$ and
Proposition~\ref{prop:dt} on the actual set of available queries.
\end{proof}

For example, take the problem of finding out whether a graph
supported on three specified vertex classes contains a triangle.
For sizes $s,t,u$ all positive, the worst case needs $st+su+tu$
queries even though no within-class pair can be an edge.
The same assertion holds for failure of bipartiteness on that
host. The two questions differ on a five-cycle drawn across the
classes. Their common threshold on cliques explains why the same
lower bound applies. When there are more classes the number of
full-depth inputs can be bounded using the number of classes in
place of the total number of vertices in Theorem~\ref{thm:mass}.

\subsection{Full-depth paths after several restrictions}
The lemma can also be used without a multipartite partition. If
$H'$ is obtained from a host $H$ by replacing each vertex by a
nonempty independent set and each edge by the corresponding
complete rectangle, then every tail bound for $D(H)$ transfers
to $D(H')$. In particular the two-value certificate of
Theorem~\ref{thm:many} can be used on the complete quotient
whenever the property is homomorphism-increasing. For a general
monotone property the equality on twins must first be checked.

There is a useful distinction between two ways of using the last
observation. A fully symmetric function of the original pair
variables may cease to be symmetric under all vertex permutations
once some of the pairs are fixed. The homology estimate still
applies to the restricted function. On the other hand, a hard input
for the restricted function need not itself be hard for every
variable in the unrestricted tree. The following consequence makes
no assertion of the latter kind.

\begin{corollary}
For every partition of $[n]$ into $m\ge k$ nonempty parts and every
decision tree for a homomorphism-increasing property with first
accepted clique $k\ge2$, there are at least $\beta(D_m)$ rejecting
graphs supported on the partition on which the tree queries every
cross pair. The same holds for accepting graphs.
\end{corollary}
\begin{proof}
Simulate the given tree while answering all within-part queries
by zero without consulting the input. Apply the preceding theorem
and the full-depth input count to the resulting tree. Its required
queries are also made by the original tree on the same graphs.
\end{proof}

\section{Parity and polynomial degree}\label{sec:degree}
Write $q(H)=|D(H)|\bmod2$ and $q_s=q(K_s)$. We use a standard
connection between alternating subgraph counts and coefficients.
For related methods in induced subgraph counting see
Roth and Schmitt \cite{RRS} and D\"orfler, Roth, Schmitt and
Wellnitz \cite{RDRSW}, and the explicit degree interpretation of
Curticapean and Neuen \cite{RCN}. Here we retain only the parity of the sum.
This loses information about signs, but is preserved exactly by
the preceding twin reduction.

\subsection{Reading coefficients from a host}
Let $f$ be the accepting indicator on all labelled graphs of order
$n$. For $A\subseteq\binom{[n]}2$ write $\mathbf1_A$ for its
incidence vector. There is a unique multilinear polynomial over
any field agreeing with $f$ on the Boolean cube. If $H$ is a
spanning graph with nonempty edge set, its coefficient at the
monomial $\prod_{e\in E(H)}x_e$ is the image in the field of
\begin{equation}\label{eq:coeff}
 c_H=\sum_{A\subseteq E(H)}(-1)^{|E(H)|-|A|}f(\mathbf1_A).
\end{equation}
Indeed evaluation at $\mathbf1_A$ sums the coefficients indexed by
subsets of $A$. Substituting in the formula, the coefficient of
each proper subset cancels by the binomial theorem, while that
of $E(H)$ remains with multiplier one. This also proves existence
and uniqueness by inversion, including the constant coefficient.

Modulo two a nonempty host has an even total number of spanning
subgraphs. Thus $c_H\bmod2=q(H)$. On a complete multipartite graph
with $m$ parts Lemma~\ref{lem:host} gives the particularly simple
formula
\[
                  c_{K_{s_1,\ldots,s_m}}\equiv q_m\pmod2.
\]
The formula holds for every choice of positive part sizes. Distinct
partitions into $m$ unlabelled parts give distinct monomials since
the nonedge relation with equality recovers the parts.

\begin{proposition}\label{prop:turan}
Let $P$ have least accepted clique $k\ge2$ and $n\ge k$. If
$k\le m\le n$ and $q_m=1$, then every partition of $[n]$ into
$m$ nonempty parts gives an odd coefficient. In particular over
every field of characteristic zero or two the degree is at least
\[
 \frac{n^2-(m-r)d^2-r(d+1)^2}{2},
 \qquad n=dm+r,\quad 0\le r<m .
\]
One can always take $m=k$.
\end{proposition}
\begin{proof}
The formula above gives the parity. The stated degree is the
number of cross pairs of the partition with $r$ parts of size
$d+1$ and the remaining parts of size $d$. At order $k$ only the
complete graph is accepted, by identifying the endpoints of any
missing edge. Thus $q_k=1$.
\end{proof}

The number of odd coefficients supplied at a given $m$ is at
least the Stirling number of the second kind counting those
partitions. This statement concerns coefficient support and
implies no comparable lower bound for circuits with intermediate
multiplication and reuse.

\subsection{An exact degree formula at threshold three}
Here the distinction between a nonzero homology group and an
odd face count becomes explicit. Write $M=\binom n2$.

\begin{theorem}\label{thm:parity}
Suppose the first accepted clique is a triangle. For every $n\ge3$
the degree over $\F$ of the accepting indicator equals
\[
 \deg_{\F}f=
 \begin{cases}
 M-1,& n\equiv2\pmod3,\\
 M,& n\equiv0,1\pmod3 .
 \end{cases}
\]
When $n\equiv2\pmod3$ every monomial missing just one edge has
coefficient one over $\F$. Over the reals the corresponding
values in the display are lower bounds.
\end{theorem}
\begin{proof}
Use the extension throughout. At order $s\ge3$, pair spanning
subgraphs by a transposition. For fixed graphs with the swapped
pair nonadjacent, folding the two vertices gives exactly $q_{s-1}$
modulo two. For fixed graphs with the pair adjacent, all common
neighbours are forbidden by triangle acceptance. The pair is
therefore an isolated edge. As in the graded Fibonacci estimate,
adding a disjoint edge to a graph preserves the answer at threshold
three. The second contribution is $q_{s-2}$. Thus
\[
 q_s=q_{s-1}+q_{s-2}\quad\text{in }\F,\qquad q_1=1,\quad q_2=0.
\]
The initial values count one and two rejected graphs respectively.
The recurrence gives the repeating pattern $1,0,1$ starting at
index one. The top coefficient is therefore odd except when
$n\equiv2\pmod3$. In that case the host obtained by removing any
one edge is complete multipartite with $n-1$ parts and contributes
$q_{n-1}=1$. This proves the exact degree over $\F$ and the
lower bounds over the reals by integrality.
\end{proof}

For $n=5$ the top parity vanishes for every such property, yet
the orbit calculation forces nonzero homology. In particular the
parity obstruction alone would miss this order. The same point
appears at every order congruent to two modulo three, including
when the Betti lower bound has already grown exponentially.

There is a useful refinement for a fixed host. For a partition
into $m$ classes, the top coefficient on the cross edges is odd
exactly when $m\not\equiv2\pmod3$, assuming $m\ge3$. If $m$ is
exceptional, merge two classes of smallest sizes $u,v$. This
deletes $uv$ edges and leaves a complete multipartite graph on
$m-1$ classes. Its monomial gives degree at least $|E(H)|-uv$.
No step requires the variable class sizes to be known to the
original unrestricted decision tree.

\subsection{An exact quantum query consequence}
In the standard bit-query model, an exact quantum algorithm using
$T$ queries gives a real multilinear polynomial of degree at most
$2T$ for its output probability \cite{RBeals}. Briefly, each
amplitude begins as a constant and is a polynomial of degree at
most $j$ after $j$ queries. An input-independent unitary takes
linear combinations. An oracle query replaces an amplitude by
$(1-x_i)$ times one amplitude plus $x_i$ times another on the
corresponding address. Summing squared absolute values on accepting
basis states gives degree at most $2T$. Multilinearization on the
cube cannot increase degree. Exactness identifies the probability
with the indicator.

For any homomorphism-increasing property we may therefore divide
the degree bound in Proposition~\ref{prop:turan} by two, rounding
up, to obtain an exact quantum query lower bound. At threshold
three this gives at least $\lceil(M-1)/2\rceil$ at all orders
and $\lceil M/2\rceil$ outside the exceptional class, by
Theorem~\ref{thm:parity}. This use of the polynomial method concerns
exact computation. An approximating polynomial can lose its highest
coefficients, so the argument gives no such conclusion for bounded
error. For quantum query bounds specifically for subgraph isomorphism
and homomorphism see Kulkarni and Podder \cite{RKP}.

\section{Periodic degree deficits with an explicit period}
\label{sec:period}

The threshold-three recurrence suggests a more general question.
Does the difference between the number of available edges and
the degree over $\F$ stabilize in any sense? For one fixed
homomorphism-increasing property we obtain an eventual period and a
finite determination theorem. Neither definability in a prescribed
logic nor a bound on the order of a minimal accepted graph is needed
apart from the clique threshold.

There is a different route to periodicity for properties expressible
in logic. The Specker--Blatter theorem and its extensions give
modular counting results for classes of finite relational structures
under logical and arity hypotheses. See Fischer and Makowsky
\cite{RFM}. Our statement concerns parity alone. The control on the
period comes from the number of levels of a tree, and the argument
remains valid for a host with an arbitrary distinguished induced
subgraph.

Fix a property at all orders, with first accepted clique $k\ge2$.
Let $h$ be the smallest power of two such that $2^h\ge k$, and put
\[
                 B=2^h,\qquad d=B-1 .
\]
Thus $h$ itself is a power of two. As $h<2\log_2 k$ for $k\ge2$,
we have $B<k^2$. All statements about a period mean that it is a
period, without requiring it to be the least one.

\begin{lemma}[A block of universal vertices]\label{lem:period}
For any finite simple graph $J$, including the graph of order zero,
write $H_u=J*K_u$ for its complete join with a clique of size $u$.
Then
\[
                 q(H_u)=q(H_{u-d})\qquad(u\ge B).
\]
In particular $q_{s+d}=q_s$ for all $s\ge1$.
\end{lemma}
\begin{proof}
Choose $B$ of the universal vertices as a binary block, fixing all
other vertices. Count rejected spanning subgraphs modulo two.
Nonfixed subgraphs lie in even-sized orbits. The invariant choices
have arbitrary outside edges allowed by the host, arbitrary full
attachments to individual outside vertices, and a subset of the
$h$ internal levels. For fixed outside choices, selecting $j$
levels gives the same answer for all $\binom hj$ subsets, by
homomorphic equivalence to a clique with the same attachments.
In $\F[x]$ we have $(1+x)^h=1+x^h$ by repeated squaring.
Every intermediate choice therefore contributes zero modulo two.
Selecting all levels forces acceptance since $B\ge k$. Selecting
none replaces the block by a single independent representative.
The resulting choices correspond bijectively to spanning subgraphs
of $J*K_{u-B+1}$ with the same answer. Taking $J$ empty gives
the final assertion.
\end{proof}

\begin{corollary}\label{cor:boundedloss}
If $k\ge3$ and $n\ge 2(d-1)$, then there is an odd coefficient
of degree at least $\binom n2-(d-1)$. More precisely set
$r=(n-1)\bmod d$ in $\{0,\ldots,d-1\}$. Every monomial missing
exactly the edges of a matching of size $r$ has odd coefficient.
\end{corollary}
\begin{proof}
At order one the unique graph is rejected. Lemma~\ref{lem:period}
therefore gives $q_{n-r}=1$. Removing a matching of size $r$ from
the complete host produces a complete multipartite graph with
$n-r$ parts. Its coefficient is odd by the twin calculation.
The size hypothesis gives room for the matching and leaves a
nonempty host. In particular for $k=3,4$ we have $d=3$ and
$n\ge4$ in this assertion.
\end{proof}

For a fixed $n$ the same result holds for an order-specific test
with the stated threshold, by applying it to the extension.
In characteristic zero it gives the degree lower bound
$\binom n2-k^2+2$ in the indicated range, and the polynomial
method gives half the degree as an exact quantum lower bound.
The order of the test matters in using the next statement,
where a single predicate governs all orders.

\begin{theorem}[Finite determination of the top coefficients]
\label{thm:period}
For a fixed homomorphism-increasing property of threshold $k\ge3$,
let $f_n$ denote its indicator at order $n$. For $n\ge3d$ the deficit
\[
                 \delta_n=\binom n2-\deg_{\F} f_n
\]
belongs to $\{0,\ldots,d-1\}$ and satisfies
$\delta_{n+d}=\delta_n$. Its entire eventual sequence is determined
by the values of the property on graphs with at most $3d-2$ vertices.
In fact the parity of each coefficient missing at most $d-1$ edges
is determined by its missing-edge pattern, $n\bmod d$, and these
same finite data.
\end{theorem}
\begin{proof}
A pattern of $j$ missing edges is a simple graph $L$ with $j$
edges and without isolated vertices, including the empty graph
when $j=0$. It uses $v\le2j$ vertices. All its realizations on
$[n]$ give the same coefficient by symmetry. The host of the
monomial is
\[
                  \overline L*K_{n-v},
\]
where complementation is on precisely the $v$ vertices of $L$.
For $0\le j\le d-1$ and $n\ge3d$ there is at least one universal
vertex outside the pattern. Repeatedly applying
Lemma~\ref{lem:period} reduces $n-v$ to its representative
$u\in\{1,\ldots,d\}$ modulo $d$. At each step before the last
the number is at least $d+1=B$. Thus the parity is
$q(\overline L*K_u)$, determined at order $v+u\le3d-2$.

For fixed $j$ there are finitely many possible $L$, all of which
fit at every order under consideration. By
Corollary~\ref{cor:boundedloss} at least one of the patterns for
$0\le j\le d-1$ gives parity one. The least $j$ with this property
is exactly the deficit. This proves the claim.
\end{proof}

\begin{example}[The first two nontrivial periods]
For $k=3$ or $4$ take $h=2$ and $d=3$. The three parity values
$q_1,q_2,q_3$ are respectively $(1,0,1)$ and $(1,0,0)$. In both
cases $q_1=1$ and $q_2=0$ because both graphs at order two are
rejected. At order three precisely the triangle is accepted for
$k=3$, and no graph for $k=4$. For every $n\ge k$ the degree
deficits are as follows.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Threshold & $n\equiv0\pmod3$ & $n\equiv1\pmod3$ & $n\equiv2\pmod3$\\
\midrule
$3$ & 0 & 0 & 1\\
$4$ & 2 & 0 & 1\\
\bottomrule
\end{tabular}
\end{center}
The first line repeats Theorem~\ref{thm:parity}. For the second,
a single missing edge has coefficient parity $q_{n-1}$ and two
disjoint missing edges have parity $q_{n-2}$. At residue zero
the first two possible degrees are excluded and the matching of
size two exists since $n\ge6$. At residue two one missing edge
suffices, and at residue one the top degree is present.
\end{example}

\subsection{Further coefficient layers}
The argument also describes any fixed number of layers below the
top degree. Given $j\ge0$ and $n\ge2j+2$, let $A_j(n)$ count the
odd coefficients missing exactly $j$ edges. For each missing-edge
pattern $L$ let $v_L=|V(L)|$, and let $\epsilon_L(n)$ be the
zero or one given by $q(\overline L*K_u)$ with
$u\in\{1,\ldots,d\}$ congruent to $n-v_L$. Then
\[
 A_j(n)=\sum_{[L]}
 \epsilon_L(n)\frac{n(n-1)\cdots(n-v_L+1)}{|\operatorname{Aut}(L)|}.
\]
The sum takes one representative of each isomorphism type and the
empty product is one. Indeed all embeddings of a fixed pattern
with the same edge set differ by an automorphism, and the host is
nonempty. Thus along each residue class the count is a polynomial
in $n$ of degree at most $2j$. The only possible degree-$2j$
term comes from the matching. Its coefficient is
$q_{n-j}/(2^j j!)$ on that residue class. This gives an exact
leading term when it is nonzero, even if the property has no
specified description beyond its finite table on small graphs.

The counting formula isolates why the finite table suffices.
A monomial close to full degree has few vertices incident with
an omitted edge. The other vertices are interchangeable in the
host, though the spanning subgraphs being counted may have no
symmetry. The periodic contraction uses the symmetry before
summing. It does not assert a contraction of arbitrary inputs or
a comparison of the full integer coefficients.

\section{Templates, colourings and universal tests}\label{sec:templates}

We collect several ways to obtain the order condition of
Theorem~\ref{thm:core}. They give the same worst-case query cost to
properties with very different evaluation algorithms once the graph
is fully known. In this section the templates, parameters and Boolean
combinations may all vary with $n$. The threshold in each statement
refers to the indicated increasing orientation of the answer.

\subsection{Source and target templates}

For a finite graph $F$ with an edge consider $P_F(G)=[F\to G]$.
Composition makes this homomorphism-increasing. Its first accepted
clique is $K_{\chi(F)}$ by the definition of a proper colouring.
Thus every order $n\ge\chi(F)$ gives an evasive problem. Even
when $F$ has many more than $n$ vertices, the natural threshold
is its chromatic number. On a multipartite host the number of
parts plays the same role.

By contrast, for a nonempty finite target $T$, consider
$Q_T(G)=[G\not\to T]$. If $G\to H$ and $H\to T$, composition
would contradict $Q_T(G)=1$. The first accepted clique is
$K_{\omega(T)+1}$, since a map on a clique is injective.
Flipping the output gives the query bound for $T$-colourability
itself. The mod-two nonvanishing assertion in this formulation
concerns the complex of $T$-colourable graphs. It applies at
every order greater than $\omega(T)$.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Increasing question & First accepted order & Condition on $n$\\
\midrule
$F\to G$ & $\chi(F)$ & $n\ge\chi(F)$\\
$G\not\to T$ & $\omega(T)+1$ & $n>\omega(T)$\\
$\omega(G)\ge t$ & $t$ & $n\ge t$\\
$\chi(G)\ge t$ & $t$ & $n\ge t$\\
$\chi_f(G)\ge c$ & $\lceil c\rceil$ & $n\ge\lceil c\rceil$\\
\bottomrule
\end{tabular}
\end{center}
Here $t\ge2$ is integral and $c>1$ is real. The fractional chromatic
number $\chi_f$ can be defined as the infimum of $s/r$ over
colourings by $r$-sets from an $s$-element palette, disjoint on
edges. Pullback along a homomorphism preserves each such colouring,
and a clique on $j$ vertices requires $jr$ distinct colours.
This proves the last entry, including equality at an integer
threshold. The non-strict and strict threshold tests need not
agree when the value equals the threshold.

For the source problem it is useful to identify the distinction
from ordinary subgraph containment precisely. For each partition
of $V(F)$ into independent sets, form the graph with one vertex
per part and an edge whenever some edge of $F$ crosses those parts.
Then $F\to G$ if and only if $G$ contains one of the resulting
graphs as a subgraph. The fibres of a map give the forward
implication, and the projection followed by an embedding gives the
reverse. This is the compression operation used in the subgraph
literature \cite{RCKS}. In particular a fixed source gives a finite
containment family. Shi's eventual theorem \cite{RShi} applies to
that family for sufficiently large orders. The present argument
uses the closure under compression to obtain all nonconstant orders
and homology, including when the source changes with the order.

\begin{example}[Odd cycles]
For $t\ge1$ a graph receives $C_{2t+1}$ exactly when it contains
an odd cycle of length at most $2t+1$. A map gives a closed walk
of that length. Splitting at a repeated vertex produces two shorter
closed walks, at least one odd, and iterating gives an odd cycle.
Conversely traverse the shorter cycle and insert enough backtracks
to obtain the desired walk. Thus the test is evasive for every
$n\ge3$, including for $t$ chosen as a function of $n$. A triangle
already receives every such source. Asking for an injective copy
of that particular cycle is a different question.
\end{example}

\subsection{Combining tests}

Suppose $R_1,\ldots,R_s$ are homomorphism-increasing and have
thresholds $k_i$. For a monotone Boolean function $\Psi$ the
property
\[
                P(G)=\Psi(R_1(G),\ldots,R_s(G))
\]
is again homomorphism-increasing. Its value at $K_j$ is
$\Psi([j\ge k_1],\ldots,[j\ge k_s])$. Constants can be handled
by replacing the corresponding input with zero or one. Whenever
the value changes between $K_1$ and $K_n$, the first change gives
the threshold for the results of this paper. The formula on
cliques determines when the property becomes nonconstant. It
does not determine its full truth table.

For instance let $P$ require that $G$ receive a five-cycle and
fail to map to a five-cycle. Each requirement alone first holds on
$K_3$, hence so does the conjunction. The five-cycle satisfies
the first and fails the second. The triangle satisfies both.
A seven-cycle has no odd closed walk of length five, and the
presence of a longer odd cycle alone does not force this combined
test. The result at every order at least three includes the
graded bound of Theorem~\ref{thm:fib} and the degree formula of
Theorem~\ref{thm:parity}.

There is a converse description at a fixed order. Any
homomorphism-increasing nonconstant property on $[n]$ is an OR of
the tests $F\to G$ over its accepted graphs $F$ at that order.
The identity gives one implication, and closure gives the other.
Equivalently it is an AND of the tests $G\not\to T$ over rejected
graphs $T$. One may keep just representatives of minimal accepted
or maximal rejected equivalence classes, respectively, in the
finite partial order obtained by identifying homomorphically
equivalent graphs. This description can be extremely long.
The proof of nonvanishing never expands it.

\section{Products, graph capacity and spectral points}\label{sec:capacity}

A parameter defined by unlimited repetitions may still pose a
finite question about an adjacency matrix of a given size. This
section gives examples where even allowing all computation between
successive edge observations does not save one query. The passage
to a supremum uses ordinary order preservation and does not require
that a maximizing power exist.

\subsection{Disjunctive powers}
For a nonempty graph $G$ let $G^{\vee t}$ have words of length $t$
as vertices, two words being adjacent if they are adjacent in
at least one coordinate. Set
\[
       c_t(G)=\omega(G^{\vee t})^{1/t},\qquad
       C(G)=\sup_{t\ge1} c_t(G).
\]
For any homomorphism $G\to H$ the coordinatewise map gives
$G^{\vee t}\to H^{\vee t}$ and is injective on each clique.
It follows that each $c_t$ and $C$ are nondecreasing along
homomorphisms. The Cartesian product of a clique at length $s$
and one at length $t$ gives a clique at length $s+t$. In particular
the limit of $c_t$ exists and equals the supremum. Indeed for
fixed $s$ write $t=qs+r$ and use at least $q$ copies of the
length-$s$ clique, fixing the other coordinates. Taking a lower
limit gives at least $c_s$, and then take the supremum over $s$.
For every $j\ge1$, $K_j^{\vee t}$ is complete on $j^t$ vertices.

\begin{theorem}\label{thm:capacity}
Fix $1<c\le n$. Each of the following questions requires all
$\binom n2$ queries in the deterministic worst case.
\begin{enumerate}
\item Is $C(G)\ge c$?
\item Does $c_t(G)\ge c$ for at least one positive integer $t$?
\item For a fixed nonempty set of positive integers $I$, does
$c_t(G)\ge c$ for every $t\in I$?
\item Is $\sup_{t\in I} c_t(G)\ge c$?
\end{enumerate}
The increasing tests all have first accepted clique order
$\lceil c\rceil$, and hence the same bounds from
Theorems~\ref{thm:mass} and \ref{thm:period} when applicable.
\end{theorem}
\begin{proof}
The inequalities are preserved coordinatewise by each
homomorphism, with the same index in every finite-power test.
All four questions at $K_j$ reduce to $j\ge c$.
Theorem~\ref{thm:core} applies.
\end{proof}

At an equality threshold the supremum test and the existence
of a witnessing length are logically different formulations.
We do not require an example separating them. For a strict
threshold $C(G)>c$, some finite power necessarily gives a strict
witness by the definition of supremum. Its first accepted clique
has order $\lfloor c\rfloor+1$, if this order is available.

In the conventional notation for Shannon capacity \cite{RShannon},
the strong product $H^{\boxtimes t}$ has adjacent distinct words
when at each coordinate they are equal or adjacent in $H$.
The complement on distinct words gives
\[
             \overline{H^{\boxtimes t}}=(\overline H)^{\vee t},
       \qquad
             \Theta(H)=\sup_t\alpha(H^{\boxtimes t})^{1/t}
                       =C(\overline H).
\]
Complementing the input is implemented by reversing every answer
to an adjacency query. Thus the full query cost transfers to
$\Theta$ without changing the number of observations. The natural
increasing orientation for $C$ uses the complementary graph.
The homology statements should be read in that orientation.

\begin{example}[A separating threshold]
Label the five-cycle by residues modulo five, with adjacent
differences $\pm1$. In its second disjunctive power the five
words $(i,2i)$ form a clique. A nonzero difference is either
$\pm1$ or becomes $\pm1$ on doubling. Thus $c_2(C_5)\ge\sqrt5$
while $c_1(C_5)=2$. The cycle is isomorphic to its complement,
and Lov\'asz's theorem gives $\Theta(C_5)=\sqrt5$ \cite{RLovasz}.
The comparison with $\sqrt5$ at length two and the asymptotic
comparison are therefore both positive here, while the
length-one comparison is negative. All three questions have
threshold three on cliques, so their full-depth counts satisfy the
same Fibonacci bound.
\end{example}

\subsection{A simultaneous statement for spectral points}
Write $H\preceq H'$ when $\overline H\to\overline{H'}$.
Let $\mathcal X$ denote the graph spectrum in the sense of Zuiddam
\cite[Theorem 1.1]{RZuiddam}. A member $\phi$ is a real nonnegative
function monotone for $\preceq$, additive under disjoint union,
multiplicative under strong product, and normalized by
$\phi(K_1)=1$. In particular $\phi(\overline{K_j})=j$.
Zuiddam's characterization gives
$\Theta(H)=\min_{\phi\in\mathcal X}\phi(H)$.

For a nonempty collection $\mathcal Y\subseteq\mathcal X$ and
a coordinatewise nondecreasing map
$A:[0,\infty)^{\mathcal Y}\to\{0,1\}$ consider
\[
               G\longmapsto A\big((\phi(\overline G))_{\phi\in\mathcal Y}\big).
\]
If $A$ distinguishes the constant vectors of ones and of $n$'s,
this property is evasive. Its first accepted clique is the first
integer $j$ for which $A$ accepts the constant vector of $j$'s.
Indeed $G\to G'$ implies $\overline G\preceq\overline{G'}$, and
the constant vectors occur on the cliques. This argument covers
infima, suprema, individual spectral points, and tests requiring a
whole collection of simultaneous bounds. It needs no hypothesis of
continuity or effective enumeration of the collection. The spectral
characterization is useful to identify one particular minimum with
capacity. The query argument itself uses only monotonicity and
normalization.

These are exact statements for the decision-tree model at fixed
order. For a finite domain every predicate admits a finite truth
table, and the tree may have unbounded description length. No
algorithm for computing an arbitrary spectral point from its
description, deciding a capacity comparison uniformly in $n$, or
bounding the first witnessing power is implicit here.

\section{Scope of the method}
The all-orders theorem has two logically separate features.
The symmetry of the internal block determines which chains split
off from its fixed complex. Closure under homomorphisms determines
what graph question remains after the block is replaced by a clique.
For a general increasing predicate the matching switch still gives
the first kind of information, as Theorem~\ref{thm:mswitch} shows.
The new outside question need not have the same form or retain
nontrivial homology. It is the control of that question which makes
the induction possible here.

There are also two distinct kinds of uniformity. The full-depth
result and the estimates in Theorem~\ref{thm:mass} allow a different
predicate at each order. A periodic degree sequence compares answers
at different orders and requires a common predicate. A uniform
threshold alone does not identify the finite table in
Theorem~\ref{thm:period}. Finally, the exponential full-depth count
excludes a tree that saves a query on all but a smaller set of
exceptional inputs. It does not specify one set of that size which
is hard for every tree.

\paragraph{Authorship and verification.}
Artificial intelligence tools assisted with the mathematics,
literature searches, drafting, illustrations and proof review.
The arguments have been reviewed informally. No formal proof
verification is claimed.

\end{document}